\documentclass[11pt,a4paper]{article}

\usepackage[affil-it]{authblk}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs}
\usepackage[margin=2.4cm]{geometry}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  unicode=true, pdflang={en},
  pdfauthor={Nicolas, J\'er\^ome},
  pdfsubject={Aluthge transform, self-commutator, Frobenius norm,
    weighted cyclic shift. 2020 MSC: Primary 15A60; Secondary 47A30, 47B20.},
  pdfkeywords={Aluthge transform, lambda-Aluthge transform, self-commutator,
    Frobenius norm, Hilbert-Schmidt norm, weighted cyclic shift,
    polar decomposition, optimal constant, matrix norm inequality,
    Huang-Tam conjecture},
  pdftitle={The sharp uniform Frobenius bound for self-commutators under Aluthge transforms},
  pdfdisplaydoctitle=true,
  bookmarksnumbered=true
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}

\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathbb M}
\newcommand{\F}{\mathrm F}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\diag}{diag}
\title{The sharp uniform Frobenius bound for self-commutators under Aluthge transforms}
\author{J\'er\^ome Nicolas\thanks{E-mail: \texttt{jerome.nicolas@ac-aix-marseille.fr}}}
\affil{Lyc\'ee Saint Charles, 5 rue Guy Fabre, 13001 Marseille, France}
\date{2 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Huang and Tam conjectured that one Aluthge step never increases the
Frobenius norm of the self-commutator of a complex matrix. Zhang
disproved the conjecture and asked how large the increase can be.
We prove that the sharp factor over all matrix sizes and parameters
$0<\lambda<1$ is $\sqrt2$. Nilpotent weighted shifts approach this
factor near either endpoint, while in fixed size $n$ the optimal factor
tends to $\sqrt{2(n-1)/n}$. The smallest counterexamples have size
three and rank two for $\lambda\ne1/2$, and size four and rank three
for the usual transform $\lambda=1/2$. In each case the minimum number
of distinct singular values is three. For the usual transform, weighted
cycles reduce to paths whose optima increase strictly with length.
Their limit is a supremum over nondecreasing profiles on the half-line.
An explicit path and the uniform estimate improve Zhang's bounds
$1.0986\le C_{1/2}\le2$ to $1.1344<C_{1/2}\le\sqrt2$.

\end{abstract}


\section{Introduction}\label{sec:introduction}

Aluthge introduced his transform in the study of $p$-hyponormal
operators \cite{Aluthge1990}. For a complex $n\times n$ matrix
$A=UP$ in polar form, with $P=|A|=(A^*A)^{1/2}$ and $U$ unitary, the
$\lambda$-Aluthge transforms, which include the usual transform
$\Delta=\Delta_{1/2}$, are defined by
\[
 \Delta_\lambda(A)=P^\lambda U P^{1-\lambda},\qquad 0<\lambda<1.
\]
When $P$ is singular, $P^{1-\lambda}$ maps into its range, where the
action of $U$ is uniquely determined by $A$. We use $\M_n(\C)$ for
the complex $n\times n$ matrices, $\R_+=[0,\infty)$ for the nonnegative reals, $[X,Y]=XY-YX$ for the commutator and
$\|X\|_{\F}=(\operatorname{tr}X^*X)^{1/2}$ for the Frobenius norm.

The quantity $\|[A^*,A]\|_{\F}$ vanishes precisely when $A$ is normal.
What happens to it as the transform is iterated? For fixed $\lambda$,
the iterates stay bounded, and every accumulation point is normal
\cite[Proposition~4.1]{AMS2005}, \cite[Theorem~1.4(i)]{HuangTam2007}.
By continuity their self-commutator norms therefore tend to zero.
Huang and Tam conjectured that these norms are nonincreasing at every
step \cite[Conjecture~3.3]{HuangTam2007}. Their conjecture, also recorded
by Zhan \cite[Conjecture~21]{Zhan2008}, is the inequality
\begin{equation*}\tag{HT}\label{eq:HT}
 \|[\Delta_\lambda(A)^*,\Delta_\lambda(A)]\|_{\F}
 \le \|[A^*,A]\|_{\F}
 \qquad(A\in\M_n(\C),\ 0<\lambda<1).
\end{equation*}
The convergence of the iterates themselves has a separate history.
For the usual transform, Jung, Ko and Pearcy formulated the convergence
problem and proved normality of accumulation points \cite{JKP2003}, a
conclusion obtained independently by Ando \cite{Ando2004}. Ando and
Yamazaki proved convergence in size two \cite{AY2003}. Antezana, Pujals and Stojanoff treated
diagonalisable matrices \cite{APS2008} and subsequently proved
convergence for all complex matrices and all $0<\lambda<1$
\cite[Theorem~6.1, p.~1611]{APS2011}.

Zhang disproved \eqref{eq:HT} by exhibiting a weighted cyclic shift of
size four for $\lambda=1/2$ \cite{ZhangPreprint,Zhang2026}. Such a
shift sends each standard basis vector $e_i$ to $p_i e_{i+1}$, with indices
read modulo $n$. Zhang's example shows that a single step can increase
a quantity that eventually tends to zero.
To measure the increase, we restrict to nonnormal matrices, since both
sides of \eqref{eq:HT} vanish on normal ones, and write
\[
 Q_\lambda(A)=\frac{\|[\Delta_\lambda(A)^*,\Delta_\lambda(A)]\|_{\F}}
                       {\|[A^*,A]\|_{\F}}.
\]
The associated optimal constants are
\[
 C_{\lambda,n}=\sup_{\substack{A\in\M_n(\C)\\ A\ {\rm nonnormal}}}Q_\lambda(A),
 \qquad C_\lambda=\sup_{n\ge2}C_{\lambda,n},\qquad
 C_*=\sup_{0<\lambda<1}C_\lambda .
\]
Zhang asked for $C_\lambda$ and $C_*$ in Questions~1.3 and~1.4 of his
preprint \cite{ZhangPreprint}, whose numbering we use when citing his
results. Our first result answers the second question
and gives the endpoint behaviour in the first.

\begin{theoremA}
The optimal uniform factor is $C_*=\sqrt2$, and
$\lim_{\lambda\downarrow0}C_\lambda=\lim_{\lambda\uparrow1}C_\lambda=\sqrt2$.
If the size $n\ge2$ is fixed, then
\[
 \lim_{\lambda\downarrow0}C_{\lambda,n}
 =\lim_{\lambda\uparrow1}C_{\lambda,n}=\sqrt{\frac{2(n-1)}n}.
\]
\end{theoremA}

The proof of the uniform estimate starts from Zhang's decomposition of
the transformed self-commutator. Its two terms involve the distances
from a weighted geometric mean to the two endpoints of a real interval.
Estimating their squares together gives the improvement from $2$ to
$\sqrt2$ (Theorem~\ref{thm:joint}). To see why this factor is sharp,
consider a shift whose squared weights rise in small equal steps before
falling from two to one and then to zero. As $\lambda\downarrow0$, the
two unit drops merge into a single drop of size two. Lengthening the
gradual rise makes its contribution arbitrarily small
(Theorem~\ref{thm:sharp-uniform}). At fixed size the same shift gives
the largest endpoint limit among fixed matrices
(Proposition~\ref{prop:fixed-matrix-endpoint}). Allowing the matrix to
vary with $\lambda$ requires a further argument, given in
Appendix~\ref{app:endpoint-limit}, which also identifies the sequences
approaching the optimum.

The large shifts explain the uniform constant, but how many dimensions
are needed for the first failure of \eqref{eq:HT}? At the midpoint
$\lambda=1/2$, the answer changes even though the number of distinct
singular values required stays the same.

\begin{theoremB}
Among matrices satisfying $Q_\lambda(A)>1$, the least size, the least
rank and the least number of distinct singular values are given below.
For each $\lambda$ a single matrix attains all three minima. Zero counts
as a singular value when present.
\[
\begin{array}{lccc}
 \toprule
 &\text{Size}&\text{Rank}&\text{Number of distinct singular values}\\
 \midrule
 \lambda\ne 1/2&3&2&3\\
 \lambda=1/2&4&3&3\\
 \bottomrule
\end{array}
\]
\end{theoremB}

Theorem~\ref{thm:dimension-two} gives strict decrease in size two,
and in rank one the transform is normal (Corollary~\ref{cor:least-rank}).
For $\lambda\ne1/2$, perturbing the middle weight of the three-cycle
$(1,\sqrt x,0)$ near $x=1$ produces expansion in size three and rank
two (Theorem~\ref{thm:dimension-three}). At $\lambda=1/2$,
Theorem~\ref{thm:three-midpoint} gives contraction for every matrix
of size three. Proposition~\ref{prop:rank-compression} reduces the
supremum in rank $r\ge2$ to size $2r-1$, so the size-three result
also rules out expansion in rank two in every dimension. The four-cycle
$(0,1,2^{1/4},1)$ expands in rank three, giving the size and rank
minima in the second row.

Both examples have three distinct singular values. A matrix with a
single singular value is normal, and Theorem~\ref{thm:two-singular-values}
bounds the quotient by one for two distinct singular values at every
$\lambda$. This proves minimality in the last column. For the usual
transform and singular values $1$ and $s\in[0,1)$, the optimal squared
quotient is $\max\{1+s^2,4s\}/(1+s)^2$
(Corollary~\ref{cor:two-singular-midpoint}).

To study $C_{1/2}$ beyond size three we return to Zhang's class of
examples. The self-commutator of a weighted cyclic shift is diagonal
and its transform is again a shift, so both sides of \eqref{eq:HT} can be read
from successive weights. Let $\Gamma_n$ denote the supremum of
$Q_{1/2}$ on nonnormal weighted cyclic shifts of size $n$. A path
of $m$ weights $a_1,\ldots,a_m$ is realised on the cycle
$(0,a_1,\ldots,a_m)$, and $B_m$ denotes the supremum on these paths.

\begin{theoremC}
For $n\ge3$, $C_{1/2,n}$ equals the supremum over singular nonnormal
matrices of size $n$. For weighted cyclic shifts one has
$\Gamma_n=B_{n-1}$ in every size $n\ge2$. The path constants $B_m$
increase strictly with $m$. Their limit is the supremum over paths
obtained by reflecting a nondecreasing sequence of weights about its
last weight, which is taken twice.
\end{theoremC}

The reductions at fixed size come from subtracting the smallest singular value from
the positive polar factor while keeping its unitary factor fixed
(Proposition~\ref{prop:polar-translation}). An invertible matrix with
quotient at least one then gives a singular matrix with a strictly
larger quotient. For a shift this produces a zero weight, at which the
cycle splits into paths. The squared quotient of the cycle is a
weighted average of the squared quotients of its paths
(Theorems~\ref{thm:block-decomposition} and~\ref{cor:cycles-paths}).
In particular $\Gamma_3=1$ and
$\Gamma_4=\sqrt{(1+\sqrt2)/2}$, so the singular limit of
Zhang's midpoint family attains the optimum over all four-cycles. The five- and six-cycle
suprema are $B_4\approx1.123191$ and $B_5\approx1.130620$.
When the size is free, duplicating the weight at each change of direction
preserves the denominator and can only increase the numerator. The cycle
then splits at the repeated weights into monotone pieces. Reflecting a
piece and translating its minimum to zero gives the symmetric paths of
Theorem~\ref{thm:monotone-paths}. Corollary~\ref{cor:half-line} identifies
the limiting variational problem, while Proposition~\ref{prop:strict-path-growth}
shows that no finite path attains its supremum.

\begin{theoremD}
For the usual transform, $1.1344<C_{1/2}\le\sqrt2$.
\end{theoremD}

The new lower bound in the table is the quotient of a palindromic path
with twelve integer weights (Proposition~\ref{prop:midpoint-shift-bounds}).
The inequality is strict because this quotient is at most
$B_{12}<B_\infty\le C_{1/2}$ by Proposition~\ref{prop:strict-path-growth}.
The upper bound follows from Theorem~\ref{thm:joint}.
\[
\begin{array}{lcc}
\toprule
 &\text{Zhang \cite{ZhangPreprint,Zhang2026}}&\text{This paper}\\
\midrule
 C_* & \bigl[\sqrt{3/2},\,2\bigr] & \{\sqrt2\}\\[4pt]
 C_{1/2} & \bigl[\sqrt{(1+\sqrt2)/2},\,2\bigr]
 & \left(\sqrt{\dfrac{1\,498\,887\,401}{1\,164\,759\,626}},\,\sqrt2\right]\\
\bottomrule
\end{array}
\]
At the midpoint the lower bound rises from $1.098684\ldots$ to
$1.134400\ldots$, while the upper bound falls from $2$ to
$\sqrt2=1.414213\ldots$.

Section~\ref{sec:prelim} collects the properties of the transform used
in the proof of Theorem~A. Sections~\ref{sec:low-dim}--\ref{sec:rank-spectrum}
determine what happens in small dimension, at fixed rank and for two
distinct singular values. Sections~\ref{sec:cyclic}--\ref{sec:B5} develop
the path problem and compute its first optima. Section~\ref{sec:shiftbounds}
proves the reduction to monotone paths and the two bounds for their
supremum, including the integer example in Theorem~D. The remaining midpoint questions are
collected in Section~\ref{sec:consequences}. Readers interested primarily
in weighted shifts at the midpoint can pass from the shift formulas in
Proposition~\ref{prop:cyclic-formulas} and the translation inequality in
Proposition~\ref{prop:polar-translation} directly to Section~\ref{sec:cyclic}.

\section{Preliminaries}\label{sec:prelim}

Two elementary properties of the transform will be used in different
ways. Preservation of the characteristic polynomial is particularly
useful in size two, where the spectrum and the Frobenius norm together
determine the norm of the self-commutator. The equality case in the
norm estimate will also tell us whether the uniform factor can be
attained. We recall the standard properties from \cite{AMS2005} and
give the argument that identifies the equality case.

\begin{proposition}\label{prop:classical}
For $A\in\M_n(\C)$ and $0<\lambda<1$, the matrices $A$ and
$\Delta_\lambda(A)$ have the same characteristic polynomial, and
$\norm{\Delta_\lambda(A)}_{\F}\le\norm{A}_{\F}$, with equality
precisely when $A$ is normal.
\end{proposition}

\begin{proof}
The characteristic polynomials agree because reversing the two factors
$P^\lambda$ and $UP^{1-\lambda}$ of $\Delta_\lambda(A)$ gives $A=UP$.
In an orthonormal eigenbasis of $P$, write
$P=\diag(p_1,\ldots,p_n)$ and $U=(u_{ij})$. The weighted
arithmetic--geometric mean inequality gives
\[
 \norm{\Delta_\lambda(A)}_{\F}^2
 =\sum_{i,j}p_i^{2\lambda}p_j^{2(1-\lambda)}|u_{ij}|^2
 \le\sum_{i,j}\bigl(\lambda p_i^2+(1-\lambda)p_j^2\bigr)|u_{ij}|^2
 =\norm{A}_{\F}^2,
\]
where the last equality uses the unit norms of the rows and columns
of $U$. Equality holds exactly when $p_i=p_j$ on every pair with
$u_{ij}\ne0$, which means that $U$ commutes with $P$. By uniqueness
of the positive square root, this is equivalent to
$UP^2U^*=P^2$, the normality condition for $A$.
\end{proof}

Taking the adjoint exchanges the two powers of $P$ in the definition
of the transform. Since adjunction preserves the Frobenius norm of the
self-commutator, the two ends of the parameter interval give the same
optimal constants.

\begin{proposition}\label{prop:lambda-symmetry}
For every $n\ge2$ and $0<\lambda<1$,
$C_{\lambda,n}=C_{1-\lambda,n}$ and $C_\lambda=C_{1-\lambda}$.
\end{proposition}

\begin{proof}
From $|A^*|=UPU^*$ and $A^*=U^*|A^*|$ we obtain
\[
 \Delta_{1-\lambda}(A^*)=(UPU^*)^{1-\lambda}U^*(UPU^*)^\lambda
 =U\Delta_\lambda(A)^*U^* .
\]
Thus $Q_{1-\lambda}(A^*)=Q_\lambda(A)$ for every nonnormal $A$,
and taking suprema gives both assertions.
\end{proof}

The examples below belong to the same class as Zhang's counterexample.
For nonnegative weights $p_1,\ldots,p_n$, the weighted cyclic shift
$A$ sends $e_i$ to $p_i e_{i+1}$ in the standard orthonormal basis,
with indices read modulo $n$. We refer to the weight vector as a cycle.
What makes this class convenient is that one Aluthge step again gives
a weighted cyclic shift, so that both self-commutators can be read from
their diagonal entries.

\begin{proposition}\label{prop:cyclic-formulas}
Let $A$ be the weighted cyclic shift with weights $p_i\ge0$.
For $0<\lambda<1$ the weights of $\Delta_\lambda(A)$ are
$w_i=p_i^{1-\lambda}p_{i+1}^\lambda$, and
\[
 \norm{[A^*,A]}_{\F}^2=\sum_{i=1}^n(p_i^2-p_{i-1}^2)^2,
 \qquad
 \norm{[\Delta_\lambda(A)^*,\Delta_\lambda(A)]}_{\F}^2
     =\sum_{i=1}^n(w_i^2-w_{i-1}^2)^2 .
\]
For $\lambda=1/2$ the second sum equals
$\sum_i p_i^2(p_{i+1}-p_{i-1})^2$.
\end{proposition}

\begin{proof}
The polar factors are $P=\diag(p_1,\ldots,p_n)$ and the cyclic
permutation $Ue_i=e_{i+1}$, so evaluating $P^\lambda UP^{1-\lambda}$
on $e_i$ gives $w_i$. For any shift $Se_i=z_i e_{i+1}$, both $S^*S$
and $SS^*$ are diagonal, with entries $|z_i|^2$ and $|z_{i-1}|^2$.
This gives the norm formulas and, when $\lambda=1/2$, the claimed
simplification follows from $w_i^2=p_i p_{i+1}$.
\end{proof}

For complex weights the phase of each nonzero weight can be included
in the corresponding column of $U$. The moduli of the transformed
weights therefore depend only on the moduli of the original weights,
and nonnegative weights suffice when optimising over cyclic shifts.

\section{The sharp uniform constant}\label{sec:uniform}

\subsection{Estimating the two differences together}

Zhang's proof of the factor two starts by inserting $A^*A$ between
$T^*T$ and $TT^*$, where $T=\Delta_\lambda(A)$. His Heinz-type
deviation inequality bounds each of the resulting Hermitian differences
in Frobenius norm by $\norm{A^*A-AA^*}_{\F}$
\cite[Lemma~4.1 and Theorem~4.2]{ZhangPreprint}. The gain comes from
estimating their squared norms together. Once the eigenbases of $A^*A$
and $AA^*$ have been chosen, the two estimates involve the same
weighted geometric mean of each pair of eigenvalues. Since the mean lies between the two eigenvalues, the squared distances
from it to the eigenvalues sum to at most the squared distance between
them.

\begin{theorem}\label{thm:joint}
For every complex square matrix $A$ and $0<\lambda<1$, let
$T=\Delta_\lambda(A)$ and $X=A^*A$. Then
\begin{equation}\label{eq:joint}
 \norm{T^*T-X}_{\F}^2+\norm{X-TT^*}_{\F}^2
 \le \norm{A^*A-AA^*}_{\F}^2 .
\end{equation}
Consequently $\norm{[T^*,T]}_{\F}\le\sqrt2\,\norm{[A^*,A]}_{\F}$,
with strict inequality for every nonnormal $A$.
\end{theorem}

\begin{proof}
Write $A=U|A|$ and $Y=AA^*=UXU^*$. We conjugate the first difference
by $U$. For the second we use $TT^*=X^{\lambda/2}Y^{1-\lambda}X^{\lambda/2}$,
which gives
\[
\begin{aligned}
 U(T^*T-X)U^*
  &=Y^{(1-\lambda)/2}(X^\lambda-Y^\lambda)Y^{(1-\lambda)/2},\\
 X-TT^*
  &=X^{\lambda/2}(X^{1-\lambda}-Y^{1-\lambda})X^{\lambda/2}.
\end{aligned}
\]
For $W\ge0$ and $H=H^*$, an eigenbasis of $W$ gives
\[
 \operatorname{tr}(W^2H^2)-\norm{W^{1/2}HW^{1/2}}_{\F}^2
   =\tfrac12\sum_{i,j}(w_i-w_j)^2|H_{ij}|^2\ge0.
\]

Let $Xe_i=x_i e_i$ and $Yf_j=y_j f_j$ be orthonormal eigenbases.
The trace estimate yields sums with common weights
$h_{ij}=|\langle e_i,f_j\rangle|^2$. Writing
$m_{ij}=x_i^\lambda y_j^{1-\lambda}$ for the weighted geometric mean,
we obtain
\[
\begin{aligned}
 \norm{T^*T-X}_{\F}^2
  &\le \sum_{i,j}h_{ij}y_j^{2(1-\lambda)}(x_i^\lambda-y_j^\lambda)^2
    =\sum_{i,j}h_{ij}(m_{ij}-y_j)^2,\\
 \norm{X-TT^*}_{\F}^2
  &\le \sum_{i,j}h_{ij}x_i^{2\lambda}(x_i^{1-\lambda}-y_j^{1-\lambda})^2
    =\sum_{i,j}h_{ij}(x_i-m_{ij})^2 .
\end{aligned}
\]
Since $m_{ij}$ lies between $x_i$ and $y_j$, the two squared differences
sum to at most $(x_i-y_j)^2$. After summation this gives
$\sum_{i,j}h_{ij}(x_i-y_j)^2=\norm{X-Y}_{\F}^2$, as required.
This spectral argument bounds the sum of the squared norms of the two
displayed products for arbitrary $X,Y\ge0$, including singular pairs.

For the consequence, put $S=T^*T-X$ and $V=X-TT^*$. The parallelogram
identity gives
$\norm{S+V}_{\F}^2=2\norm{S}_{\F}^2+2\norm{V}_{\F}^2-\norm{S-V}_{\F}^2$.
For a nonnormal $A$, Proposition~\ref{prop:classical} gives
$\operatorname{tr}S=\norm{T}_{\F}^2-\norm{A}_{\F}^2<0$, whereas
$\operatorname{tr}V=-\operatorname{tr}S>0$. Thus $S\ne V$, which
makes the final inequality strict.
\end{proof}

\subsection{A family approaching the uniform bound}

For a shift with squared weights $x_i=p_i^2$,
Proposition~\ref{prop:cyclic-formulas} expresses the squared norm of
the self-commutator as the sum of the squared successive changes in
$x_i$. Under the transform, $x_i$ becomes $x_i^{1-\lambda}x_{i+1}^\lambda$.
As $\lambda\downarrow0$, a positive weight whose successor is positive
is recovered, whereas a positive weight followed by a zero disappears.
In particular, two successive drops $2\to1\to0$ become a single drop
$2\to0$, so that their contribution to the squared norm increases
from two to four. To make this increase determine the whole quotient,
we must also return from zero to two. Among $k$ increments with sum
two, the sum of their squares is smallest when all are equal, which
explains the arithmetic progression in the following construction.

\begin{theorem}\label{thm:sharp-uniform}
The optimal uniform factor satisfies
\[
 C_*=\lim_{\lambda\downarrow0} C_\lambda
     =\lim_{\lambda\uparrow1} C_\lambda=\sqrt2 .
\]
\end{theorem}

\begin{proof}
For each $k\ge1$, let $A_k$ be the weighted cyclic shift of size $k+2$
with squared weights $x_i=2i/k$ for $0\le i\le k$, followed by
$x_{k+1}=1$. We call $A_k$ the ramp shift. For $k=2$ its squared weights
are $(0,1,2,1)$, so $A_2$ is the $\varepsilon\downarrow0$ limit of
Zhang's shift with weights $(\varepsilon,1,\sqrt2,1)$
\cite[Theorem~3.3]{ZhangPreprint}.

At fixed $k$, the squared transformed weights tend to
$(0,2/k,\ldots,2,0)$ as $\lambda\downarrow0$. The $k$ equal upward
increments contribute $4/k$ to each squared norm in the limit, hence
\begin{equation}\label{eq:ramp-ratio}
 \lim_{\lambda\downarrow0}Q_\lambda(A_k)^2
  =\frac{4/k+4}{4/k+2}=\frac{2(k+1)}{k+2}.
\end{equation}
For $k=2$ this recovers Zhang's squared lower bound $3/2$. For arbitrary
$k$ it gives $\liminf_{\lambda\downarrow0} C_\lambda^2\ge
2(k+1)/(k+2)$. Letting $k$ tend to infinity proves the limit at zero
by Theorem~\ref{thm:joint}. The limit at one then follows by
Proposition~\ref{prop:lambda-symmetry}, and the uniform upper bound
together with either limit gives $C_*=\sqrt2$.
\end{proof}

\subsection{The endpoint problem for a fixed matrix}

The construction suggests a second question. If the dimension and the
matrix are both held fixed before $\lambda$ tends to zero, can any
matrix do better than the ramp of the same size? For invertible $A$ the
transform tends to $A$, so a limiting quotient larger than one has to
come from a singular matrix. The support of its positive polar factor
then determines which part of $A$ survives at the endpoint.

\begin{proposition}\label{prop:fixed-matrix-endpoint}
For every $n\ge2$,
\[
 \max_{\substack{A\in\M_n(\C)\\A^*A\ne AA^*}}
       \lim_{\lambda\downarrow0} Q_\lambda(A)
 =\sqrt{\frac{2(n-1)}n}.
\]
For $n\ge3$ the ramp shift $A_{n-2}$ attains the maximum.
\end{proposition}

\begin{proof}
Suppose that $A$ is nonnormal and has rank $r<n$. On the decomposition
$(\ker A)^\perp\oplus\ker A$, write
$A=\left(\begin{smallmatrix}B&0\\ C&0\end{smallmatrix}\right)$.
Since $|A|^\lambda$ tends to the projection onto $(\ker A)^\perp$ and
$U|A|^{1-\lambda}$ tends to $A$, the limit of $\Delta_\lambda(A)$ is
$B\oplus0$. We must therefore estimate $H=[B^*,B]$ in terms of the
self-commutator of $A$. With $G=C^*C\ge0$, block multiplication gives
\begin{equation}\label{eq:compression-block}
 \norm{[A^*,A]}_{\F}^2
 =\norm{H+G}_{\F}^2+2\norm{BC^*}_{\F}^2+\norm{G}_{\F}^2 .
\end{equation}
Writing $H=H_+-H_-$ for its positive and negative parts, we have
$\operatorname{tr}(H_+G)\ge0$. Completing the square in the remaining
terms yields
\[
 \norm{H+G}_{\F}^2+\norm{G}_{\F}^2
 \ge \norm{H}_{\F}^2-\tfrac12\norm{H_-}_{\F}^2
       +2\norm{G-\tfrac12 H_-}_{\F}^2.
\]
If $H=0$, the limiting quotient is zero. Otherwise $r\ge2$ and
$H_+$ and $H_-$ have the same positive trace $h$, because $H$ is
traceless. Since $H_+$ has rank at most $r-1$, we obtain
$\norm{H_-}_{\F}^2\le h^2\le(r-1)\norm{H_+}_{\F}^2$, whence
$\norm{H_-}_{\F}^2\le(r-1)\norm{H}_{\F}^2/r$. The completed-square inequality now gives
\[
 \norm{[A^*,A]}_{\F}^2
 \ge\norm{H}_{\F}^2-\tfrac12\norm{H_-}_{\F}^2
 \ge\frac{r+1}{2r}\norm{H}_{\F}^2.
\]
The squared limiting quotient is therefore at most
$2r/(r+1)\le2(n-1)/n$.

This also bounds the limiting quotient of any invertible nonnormal
matrix, for which the limit is one. When $n=2$ such a matrix attains
the maximum, while for $n\ge3$ the value in \eqref{eq:ramp-ratio} at
$k=n-2$ is exactly $2(n-1)/n$.
\end{proof}

If the matrix varies with $\lambda$, a singular value $e^{-c/\lambda}$
with $c>0$ tends to zero but its $\lambda$th power remains $e^{-c}$.
This is why the fixed-matrix limit alone does not determine the limit
of $C_{\lambda,n}$. Appendix~\ref{app:endpoint-limit} treats this case.

\section{Contraction and its first failure in small dimensions}\label{sec:low-dim}

Large shifts approach the uniform factor. How small can a matrix be
and still exhibit expansion? In size two the eigenvalues and the
Frobenius norm determine the norm of the self-commutator. Since one Aluthge step preserves both
eigenvalues and decreases the Frobenius norm of every nonnormal
matrix, a Schur form suffices to decide the contraction question.

\begin{theorem}\label{thm:dimension-two}
For every $0<\lambda<1$, one has $C_{\lambda,2}=1$, although
$Q_\lambda(A)<1$ for every nonnormal $A\in\M_2(\C)$.
\end{theorem}

\begin{proof}
Let $\alpha,\beta$ be the eigenvalues of $A$ and let $z$ be the
off-diagonal entry of its upper triangular Schur form. Direct
multiplication shows how the Frobenius norm determines the
self-commutator once the eigenvalues are fixed, giving
\[
 t=|z|^2=\norm{A}_{\F}^2-|\alpha|^2-|\beta|^2,\qquad
 \norm{[A^*,A]}_{\F}^2=2t\bigl(t+|\alpha-\beta|^2\bigr).
\]
The expression on the right is strictly increasing for $t\ge0$.
By Proposition~\ref{prop:classical}, $\Delta_\lambda(A)$ has the same
two eigenvalues and, when $A$ is nonnormal, a strictly smaller Frobenius
norm. The corresponding decrease in $t$ proves the strict inequality.

To see why the best uniform bound is nevertheless one, fix a nonnormal
$X\in\M_2(\C)$ and put $A_\eps=I+\eps X$ for small $\eps>0$.
Writing $P_\eps=|A_\eps|$, invertibility gives
\[
 \Delta_\lambda(A_\eps)=P_\eps^\lambda A_\eps P_\eps^{-\lambda}
 =I+\eps Y_\eps,\qquad Y_\eps=P_\eps^\lambda X P_\eps^{-\lambda}
 \longrightarrow X .
\]
Since $[(I+\eps Y)^*,I+\eps Y]=\eps^2[Y^*,Y]$, the powers of $\eps$
cancel in the quotient and $Q_\lambda(A_\eps)$ tends to one.
\end{proof}

\subsection{Perturbing two consecutive weights}

A three-dimensional shift allows the two nonzero weights of a nilpotent
chain to vary relative to one another. Setting them equal gives
quotient one for every $\lambda$, so it is enough to see whether a
small change in the second weight can increase the quotient.

\begin{theorem}\label{thm:dimension-three}
If $0<\lambda<1$ and $\lambda\ne\tfrac12$, then $C_{\lambda,3}>1$.
For the cyclic shifts with weights $(1,\sqrt{x},0)$, $x>0$, the largest
squared quotient is $F_\lambda(x_\lambda)$, where
\[
 F_\lambda(x)=\frac{x^{2\lambda}}{x^2-x+1},\qquad
 x_\lambda=
 \frac{1-2\lambda+\sqrt{1+12\lambda(1-\lambda)}}{4(1-\lambda)} .
\]
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:cyclic-formulas}, the shift $A_x$ with weights
$(1,\sqrt{x},0)$ is transformed into the shift with weights
$(x^{\lambda/2},0,0)$. Taking successive differences of the squared
weights around the cycle therefore gives
\[
 Q_\lambda(A_x)^2
 =\frac{2x^{2\lambda}}{1+(x-1)^2+x^2}=F_\lambda(x).
\]
At $x=1$ the value is one and the derivative is $2\lambda-1$. Increasing
$x$ slightly when $\lambda>1/2$, or decreasing it slightly when
$\lambda<1/2$, thus yields $F_\lambda(x)>1$.

To find the best bound from this family, observe that $F_\lambda$ tends
to zero at both ends of $(0,\infty)$. Its critical equation
$2(1-\lambda)x^2+(2\lambda-1)x-2\lambda=0$ has the sole positive
root $x_\lambda$, which consequently gives the global maximum.
Replacing the zero weight by $\eps>0$ also gives invertible shifts whose
quotients approach that of $A_x$ as $\eps$ tends to zero.
\end{proof}

\begin{corollary}\label{cor:minimal-dimension}
If $0<\lambda<1$ and $\lambda\ne1/2$, the smallest dimension of a
counterexample to the Huang--Tam conjecture is three.
\end{corollary}

\begin{proof}
Combine Theorems~\ref{thm:dimension-two} and~\ref{thm:dimension-three}.
\end{proof}

At $\lambda=1/2$ the same calculation gives
$F_{1/2}(x)=x/(x+(x-1)^2)\le1$ for every $x>0$. To settle the
dimension threshold at this parameter we must therefore control the
whole class of three-dimensional matrices.

\section{Reduction to singular matrices for the usual transform}
\label{sec:translation}

For $\Delta=\Delta_{1/2}$, a translation of the positive polar factor
permits us to lower the rank without losing a counterexample. This
will reduce the three-dimensional question to a calculation with two
positive singular values, and will later allow us to cut a weighted
cycle at a zero weight.

\begin{proposition}[Translation of the positive polar factor]\label{prop:polar-translation}
Let $P\ge0$ and let $U$ be unitary with $UP\ne PU$. For every $t>0$,
\[
 Q_{1/2}\bigl(U(P+tI)\bigr)<\max\{1,Q_{1/2}(UP)\}.
\]
In particular, if $A=U|A|$ is invertible and $Q_{1/2}(A)\ge1$, then
writing $s$ for its smallest singular value gives
$Q_{1/2}(U(|A|-sI))>Q_{1/2}(A)$. For $n\ge2$,
\[
 C_{1/2,n}=\max\bigl\{1,\,
   \sup\{Q_{1/2}(A):A\in\M_n(\C)\text{ singular and nonnormal}\}\bigr\}.
\]
When $n\ge3$, the singular matrices alone give this supremum.
\end{proposition}

\begin{proof}
Write $R=UPU^*$ and $S=U^*PU$. The quantities
$E=P-R$ and $F=U^*EU=S-P$ are unchanged when $P$ is replaced by
$P+tI$, whereas $P,R,S$ all increase by $tI$. In particular the
untransformed self-commutator changes from $P^2-R^2$ to
$P^2-R^2+2tE$, and the transformed self-commutator becomes
$(P+tI)^{1/2}(E+F)(P+tI)^{1/2}$.
Denote the squared Frobenius norms of the transformed and untransformed
commutators by $N(t)$ and $D(t)$, respectively. Expansion under the
trace then gives
\[
\begin{aligned}
 N(t)-N(0)&=2t\operatorname{tr}\bigl(P(E+F)^2\bigr)
             +t^2\norm{E+F}_{\F}^2,\\
 D(t)-D(0)&=4t\operatorname{tr}\bigl((P+R)E^2\bigr)+4t^2\norm{E}_{\F}^2 .
\end{aligned}
\]
Here $P^2-R^2=PE+ER$, so cyclicity identifies the coefficient of $4t$
in the second line with $\operatorname{tr}((P^2-R^2)E)$.
This coefficient is nonnegative, and the quadratic coefficient is
positive because $E\ne0$. Thus $D(t)>D(0)>0$ for $t>0$.

To compare the two increments, use
$\operatorname{tr}(PF^2)=\operatorname{tr}(RE^2)$ and
$\norm{F}_{\F}=\norm{E}_{\F}$. Their difference simplifies to
\[
 [D(t)-D(0)]-[N(t)-N(0)]
 =2t\operatorname{tr}\bigl(P(E-F)^2\bigr)+t^2\norm{E-F}_{\F}^2 .
\]
If $E=F$, then $E$ commutes with $U$, whence
$\operatorname{tr}(ER)=\operatorname{tr}(EP)$ and
$\operatorname{tr}(E^2)=0$, a contradiction. Since the difference of the increments is positive,
we have $N(t)-N(0)<D(t)-D(0)$. Consequently $N(t)/D(t)$ is a weighted
average of $N(0)/D(0)$ and $(N(t)-N(0))/(D(t)-D(0))<1$,
with positive weights $D(0)$ and $D(t)-D(0)$. This proves
the strict comparison after taking square roots.

If $s>0$ is the smallest eigenvalue of $|A|$, the matrix $|A|-sI$
is singular and still fails to commute with $U$. Applying the
comparison with $P=|A|-sI$ proves the reduction. The bound
$C_{1/2,n}\ge1$ follows from Theorem~\ref{thm:dimension-two} by
adjoining a zero block. For $n\ge3$ the singular shift of weights
$(1,1,0)$, extended by zeros if needed, already has quotient one.
In size two every singular nonnormal matrix has rank one, and its
transform is a scalar multiple of a projection, so its quotient is zero.
\end{proof}

\subsection{Contraction in size three}

In size three the reduction leaves polar factors with eigenvalues
$a,b,0$. The transformed self-commutator is then supported on the
first two coordinates. Its single off-diagonal entry contains the
phases of the polar unitary. A cofactor identity collects their
contribution into a nonnegative square, leaving a scalar inequality
for the squared entry moduli.

\begin{theorem}\label{thm:three-midpoint}
The usual transform satisfies $C_{1/2,3}=1$, and the Jordan block
$E_{12}+E_{23}$ attains this bound. Consequently, four is the smallest
dimension in which the usual transform can increase the Frobenius
norm of the self-commutator.
\end{theorem}

\begin{lemma}\label{lem:three-polytope}
Suppose $a\ge b\ge0$ and $h,u,v\ge0$ satisfy
$h+u\le1$, $h+v\le1$ and $u+v\le1$. Then
\begin{equation}\label{eq:three-polynomial}
 L=h(a-b)^4+a^4u+b^4v
   +4ab\bigl((a-b)h+a u\bigr)\bigl((a-b)h-b v\bigr)\ge0.
\end{equation}
\end{lemma}

\begin{proof}
Set $d=a-b$, $r=d^2h+a^2u+b^2v$ and
$q=(a^2-b^2)h+a^2u-b^2v$. Factoring $q^2-r^2$ gives
\[
 L=q^2+V(h,u,v),\qquad V(h,u,v)=d^4h+a^4u+b^4v-r^2 .
\]
Since $V$ is a linear function minus the square of a linear
function, it is concave, and it suffices to check it at the vertices
of the feasible set. These are $0,e_1,e_2,e_3$ and
$c=(1/2,1/2,1/2)$. In fact, for $h+u+v\le1$ the first four points
already give a convex decomposition, while for $h+u+v\ge1$ the
barycentric coordinates relative to $e_1,e_2,e_3,c$ are
\[
 1-u-v,\quad 1-h-v,\quad 1-h-u,\quad 2(h+u+v-1).
\]
The function $V$ vanishes at each of the first four points and also at
$c$, since $2(d^4+a^4+b^4)=(d^2+a^2+b^2)^2$. Therefore $V\ge0$
throughout the feasible set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three-midpoint}]
Proposition~\ref{prop:polar-translation} allows us to assume that $P$
is singular. Choose a basis in which $P=\diag(a,b,0)$ with $a\ge b\ge0$. Put $w_{ij}=|u_{ij}|^2$ for the entries of the unitary factor and average opposite pairs
\[
 h=\tfrac12(w_{12}+w_{21}),\qquad
 u=\tfrac12(w_{13}+w_{31}),\qquad
 v=\tfrac12(w_{23}+w_{32}).
\]
Since $(w_{ij})$ is doubly stochastic, the diagonal entries are
$w_{11}=1-h-u$, $w_{22}=1-h-v$ and $w_{33}=1-u-v$. Their
nonnegativity gives exactly the three constraints of
Lemma~\ref{lem:three-polytope}. With $d=a-b$ and $L$ as in
\eqref{eq:three-polynomial}, we shall prove
\begin{equation}\label{eq:three-square-remainder}
 \tfrac12\bigl(\norm{[A^*,A]}_{\F}^2
       -\norm{[\Delta(A)^*,\Delta(A)]}_{\F}^2\bigr)
       = L+ab|S_{12}+R_{12}|^2,
 \qquad S=U^*PU,\quad R=UPU^*.
\end{equation}

Write $D$ and $N$ for the squared norms before and after the
transform. If $(p_1,p_2,p_3)=(a,b,0)$, then
$D=\norm{P^2U-UP^2}_{\F}^2=\sum_{i,j}(p_i^2-p_j^2)^2w_{ij}$,
and pairing opposite entries yields
$D/2=h(a^2-b^2)^2+ua^4+vb^4$. On the other hand, the transformed
self-commutator $P^{1/2}(S-R)P^{1/2}$ has diagonal entries
$ab(w_{21}-w_{12})$, $-ab(w_{21}-w_{12})$ and zero, so
\[
 N/2=a^2b^2(w_{21}-w_{12})^2+ab|S_{12}-R_{12}|^2.
\]

To compute the last term, let $K=(u_{ij})_{1\le i,j\le2}$. The
unitary cofactor identity gives $\det K=(\det U)\overline{u_{33}}$,
hence $|\det K|^2=w_{33}$. In the two off-diagonal entries
\[
 S_{12}=a\overline{u_{11}}u_{12}+b\overline{u_{21}}u_{22},\qquad
 R_{12}=a u_{11}\overline{u_{21}}+b u_{12}\overline{u_{22}},
\]
the cross terms in their squared moduli have the same real part.
Expanding $|\det K|^2=|u_{11}u_{22}-u_{12}u_{21}|^2$ gives
\[
 2\operatorname{Re}(u_{11}u_{22}\overline{u_{12}u_{21}})
 =w_{11}w_{22}+w_{12}w_{21}-w_{33}.
\]
Thus
\[
 |S_{12}|^2+|R_{12}|^2
 =2h(a^2w_{11}+b^2w_{22})
   +2ab(w_{11}w_{22}+w_{12}w_{21}-w_{33}).
\]
The parallelogram identity now permits us to leave the sum
$|S_{12}+R_{12}|^2$ as a square. Using
$(w_{21}-w_{12})^2+4w_{12}w_{21}=4h^2$, we obtain
\[
\begin{aligned}
 N/2+ab|S_{12}+R_{12}|^2
  &=4ab\{h(a^2w_{11}+b^2w_{22})+ab(h^2+w_{11}w_{22}-w_{33})\}\\
  &=4ab\{d^2h-(dh+au)(dh-bv)\},
\end{aligned}
\]
where the second line substitutes the three diagonal entries above.
Subtracting this expression from $D/2$ gives
\eqref{eq:three-square-remainder}, since $(a^2-b^2)^2-4ab d^2=d^4$.
Lemma~\ref{lem:three-polytope} gives $L\ge0$ and hence $N\le D$.

For the Jordan block $J=E_{12}+E_{23}$ one has
$|J|=\diag(0,1,1)$ and $\Delta(J)=E_{23}$, so both self-commutators
have Frobenius norm $\sqrt2$ and the bound is attained. Zhang's
four-dimensional shift has quotient strictly greater than one
\cite[Proposition~2.1]{ZhangPreprint}, which gives the asserted threshold.
\end{proof}

\section{Rank and the number of singular values}\label{sec:rank-spectrum}

The contraction in size three at $\lambda=1/2$ was proved by reducing to
a matrix of rank two. This raises a question about the role of the
ambient space. If the rank stays equal to two, can additional dimensions
produce a counterexample? To answer it, we compress the unitary polar
factor to the range of $|A|$. The same examples will then lead to a
second question about the number of distinct singular values needed for
expansion.

\subsection{Reduction at fixed rank}

\begin{proposition}\label{prop:rank-compression}
Fix $0<\lambda<1$ and an integer $r\ge2$. The supremum of $Q_\lambda$
over all nonnormal complex matrices of rank $r$ equals the supremum
over the matrices of that rank and size $2r-1$.
\end{proposition}

\begin{proof}
Write $A=UP$ and decompose the space as
$\operatorname{ran}P\oplus\ker P$, so that $P=D\oplus0$ with $D>0$.
If $K$ is the compression of $U$ to $\operatorname{ran}P$, then
$\|K\|_{\mathrm{op}}\le1$ and the only possibly nonzero block of
$\Delta_\lambda(A)$ is $D^\lambda K D^{1-\lambda}$. Thus its squared
self-commutator norm $N(K)$ satisfies $N(cK)=c^4N(K)$ for $c>0$.
The squared denominator also depends only on $D$ and $K$, since
\[
 \norm{P^2-UP^2U^*}_{\F}^2
 =2\bigl(\operatorname{tr}D^4-\operatorname{tr}(D^2KD^2K^*)\bigr)
 =2\bigl(\operatorname{tr}D^4-\norm{DKD}_{\F}^2\bigr).
\]
As a result, when $N(K)>0$ and $\|K\|_{\mathrm{op}}<1$, rescaling $K$
to $K_0=K/\|K\|_{\mathrm{op}}$ increases the numerator strictly while
decreasing the denominator. It remains to realise $K_0$ as the
compression of a unitary in a controlled dimension.

Take a singular value decomposition of $K_0$, using $K_0=K$ if
$\|K\|_{\mathrm{op}}=1$. For each singular value $\sigma<1$, introduce
one extra coordinate and complete $\sigma$ to the orthogonal matrix
$\left(\begin{smallmatrix}\sigma&\sqrt{1-\sigma^2}\\
\sqrt{1-\sigma^2}&-\sigma\end{smallmatrix}\right)$. Extending the two
changes of basis by the identity on the extra coordinates now gives a
unitary with leading block $K_0$. Since at least one singular value
equals one, at most $r-1$ extra coordinates are needed. With positive
factor $D\oplus0$, the resulting matrix has rank $r$ and the quotient
just computed. Its denominator is positive, since a normal matrix would
also have $N(K_0)=0$. Adjoining a zero block brings the size to $2r-1$
without changing the quotient. Matrices with $N(K)=0$ contribute only
zero to the supremum, and the reverse bound follows by inclusion.
\end{proof}

\begin{corollary}\label{cor:least-rank}
The smallest rank for which $Q_\lambda(A)>1$ is two if
$\lambda\ne1/2$ and three if $\lambda=1/2$.
\end{corollary}

\begin{proof}
In rank one the formula with the compression $K$ makes
$\Delta_\lambda(A)$ a multiple of an orthogonal projection. For
$\lambda\ne1/2$, the three-cycle in Theorem~\ref{thm:dimension-three}
already gives a rank-two counterexample. At $\lambda=1/2$,
Proposition~\ref{prop:rank-compression} reduces rank two to size
three, where Theorem~\ref{thm:three-midpoint} gives contraction.
The four-cycle of weights $(0,1,2^{1/4},1)$ has rank three, and
Proposition~\ref{prop:cyclic-formulas} gives its squared quotient as
$(1+\sqrt2)/2>1$.
\end{proof}

The $3\times3$ Jordan block attained equality in
Theorem~\ref{thm:three-midpoint}. The following result shows that,
among matrices of rank two, this single example accounts for every
case of equality in every size.

\begin{proposition}\label{prop:rank-two-contact}
A nonnormal matrix of rank two satisfies $Q_{1/2}(A)=1$ precisely when
it is unitarily similar to a positive multiple of $J_3\oplus0$, where
$J_3=E_{12}+E_{23}$.
\end{proposition}

\begin{proof}
The strict comparison in Proposition~\ref{prop:rank-compression}
forces $\|K\|_{\mathrm{op}}=1$, so we may test equality on a
three-dimensional unitary completion. Suppose first that the two
positive singular values satisfy $a>b>0$. By
\eqref{eq:three-square-remainder} and Lemma~\ref{lem:three-polytope},
both $q=(a^2-b^2)h+a^2u-b^2v$ and $V$ in the proof of that
lemma must vanish. If the point is written as a convex combination
of vertices, $V$ is the variance of the linear function
$(a-b)^2h+a^2u+b^2v$ on those vertices, since $V$ vanishes at each one. On the five vertices $0,e_1,e_2,e_3,c$ used there,
the values whose variance is taken are, respectively,
\[
 0,\quad (a-b)^2,\quad a^2,\quad b^2,\quad a^2+b^2-ab.
\]
Consequently only vertices of the same value can have positive
coefficients in a convex decomposition of $(h,u,v)$. At a single
vertex the linear expression vanishes only at the origin, which makes
the matrix normal. The only possible coincidence between two values
occurs at $a=2b$, for the pair $e_1,e_3$. Vanishing of the linear
expression then forces $(h,u,v)=(1/4,0,3/4)$. Here $u=0$ forces
$u_{13}=u_{31}=0$, and the row and column sums of $(|u_{ij}|^2)$
give $|u_{12}|^2=1/4$ and $|u_{32}|^2=3/4$. The first and third rows
would have exactly one common nonzero coordinate, contradicting their
orthogonality.

It follows that $D=aI$. Write $1,\sigma$ for the singular values of $K$.
The squared denominator is $2a^4(1-\sigma^2)>0$, whereas $K^*K$ and $KK^*$
are each $\sigma^2I$ plus $1-\sigma^2$ times a rank-one orthogonal projection.
The squared Frobenius distance between two such projections is at most
two, with equality only if their ranges are orthogonal. Thus the
squared numerator is at most $2a^4(1-\sigma^2)^2$, and a quotient of one
forces $\sigma=0$ and $K=xy^*$ for orthogonal unit vectors $x,y$. In the
original space $Uy=x$, because its compression already has norm one,
whereas $Ux$ is a unit vector orthogonal to the support of $P$. Hence
$A/a$ sends $y$ to $x$ and $x$ to $Ux$, and vanishes on
$\operatorname{span}\{x,y\}^\perp$. This gives the asserted Jordan
block. The converse follows from $\Delta(J_3)=E_{23}$.
\end{proof}

\subsection{The optimal factor for two distinct singular values}
\label{sec:two-singular-values}

Both counterexamples in Corollary~\ref{cor:least-rank} have three
distinct singular values, including zero. To see whether two could
suffice, scale the largest singular value to one and denote the other
by $s$. The two spectral subspaces of $|A|$ give a block decomposition
in which the diagonal and off-diagonal parts of the transformed
self-commutator can be estimated separately. After normalisation, their
contributions are bounded by a weighted average of the two coefficients below.

\begin{theorem}\label{thm:two-singular-values}
Fix $0<\lambda<1$ and $0\le s<1$, and put $\alpha=s^\lambda$ and
$\beta=s^{1-\lambda}$. Among all nonnormal matrices with distinct
singular values $1,s$, the supremum of $Q_\lambda(A)^2$ over all sizes
and multiplicities is
\[
 \max\left\{
   1-\frac{(\alpha^2+\beta^2)(1-\alpha^2)(1-\beta^2)}{(1-s^2)^2},
   \left(\frac{\alpha+\beta}{1+s}\right)^2
 \right\}.
\]
The four-cycle with weights $(1,1,s,s)$ attains the first coefficient.
The second is approached by taking the polar unitary to be a plane
rotation with angle tending to zero. Adjoining a normal block gives the
same limit in size four. When the second coefficient is larger than
the first, every nonnormal matrix has a smaller squared quotient. The
supremum is strictly less than one for $s>0$ and equals one for $s=0$.
\end{theorem}

\begin{proof}
In the two spectral subspaces of $P=|A|$ the polar decomposition and
transform have the block forms
\[
 P=\begin{pmatrix}I&0\\0&sI\end{pmatrix},\qquad
 U=\begin{pmatrix}Z&B\\ C&W\end{pmatrix},\qquad
 T=\Delta_\lambda(A)
  =\begin{pmatrix}Z&\beta B\\ \alpha C&sW\end{pmatrix}.
\]
Write $H=BB^*$, $x=1-\alpha^2$ and $y=1-\beta^2$. The matrices
$BB^*,B^*B,C^*C,CC^*$ have the same nonzero eigenvalues, with
multiplicities, because $BB^*=I-ZZ^*$ and $C^*C=I-Z^*Z$ are
unitarily similar. In particular,
\[
 D=\norm{[A^*,A]}_{\F}^2
   =\norm{P^2U-UP^2}_{\F}^2
   =2(1-s^2)^2\operatorname{tr}H>0.
\]
For $M=T^*T-TT^*$, orthogonality of the block rows and columns gives
\[
 \begin{aligned}
 M_{11}&=yBB^*-xC^*C, &
 M_{22}&=\beta^2x B^*B-\alpha^2y CC^*,\\
 M_{12}&=\beta x Z^*B-\alpha y ZC^* .
 \end{aligned}
\]
Each diagonal block is a difference of two positive semidefinite
matrices, whose Frobenius inner product is nonnegative. Dropping
these cross terms therefore bounds the sum of the two squared diagonal
norms by $[x^2(1+\beta^4)+y^2(1+\alpha^4)]\operatorname{tr}(H^2)$.
For the off-diagonal blocks the relevant quantity is
$\operatorname{tr}(H-H^2)$, since it equals both
$\norm{Z^*B}_{\F}^2$ and $\norm{ZC^*}_{\F}^2$ by the formulas
for $BB^*$ and $C^*C$. The triangle inequality consequently gives
\[
 2\norm{M_{12}}_{\F}^2\le
 2(\beta x+\alpha y)^2\operatorname{tr}(H-H^2).
\]
When we add these estimates and divide by $D$, the factors
$\operatorname{tr}(H^2)/\operatorname{tr}H$ and
$1-\operatorname{tr}(H^2)/\operatorname{tr}H$ give two nonnegative
weights summing to one, since $0\le H\le I$. Their coefficients simplify
to the two numbers in the statement by the identities
$x+\alpha^2y=y+\beta^2x=1-s^2$ and
$\beta x+\alpha y=(\alpha+\beta)(1-s)$.
Moreover $D>0$ implies $\operatorname{tr}H>0$. Hence $H\ge0$ also
has $\operatorname{tr}(H^2)>0$, so the weight of the first coefficient
is strictly positive. If the second coefficient is larger, this weighted
average lies strictly below it.

For the first coefficient take the cyclic shift with weights $(1,1,s,s)$.
The original squared weights are $(1,1,s^2,s^2)$, while the transformed
squared weights are $(1,\alpha^2,s^2,\beta^2)$. The cyclic differences
in Proposition~\ref{prop:cyclic-formulas} give
$D=2(1-s^2)^2$ and
$\norm{M}_{\F}^2=x^2+\alpha^4y^2+y^2+\beta^4x^2$, so the squared
quotient is exactly the first coefficient.

For $0<s<1$, the square root of the second coefficient already
occurs in the local estimate of Huang and Tam near an invertible normal
matrix. With $P=\diag(1,s)$, their factor in
\cite[Lemma~2.10, equation~(2.30)]{HuangTam2007} is
$(s^\lambda+s^{1-\lambda})/(1+s)$. To approach the second coefficient
for any $0\le s<1$, set $P=\diag(1,s)$ and
$U=\left(\begin{smallmatrix}\cos\theta&\sin\theta\\
-\sin\theta&\cos\theta\end{smallmatrix}\right)$ with
$0<\theta<\pi/2$. Here $D=2(1-s^2)^2\sin^2\theta$, while
$M_{12}=(\beta x+\alpha y)\sin\theta\cos\theta$ and both diagonal entries
are $O(\sin^2\theta)$. The squared quotient tends to the second
coefficient as $\theta\downarrow0$, also in size four after adjoining
the normal block $\diag(1,s)$.

Finally, when $0<s<1$, the subtracted term in the first coefficient is
positive, and $1+s-\alpha-\beta=(1-\alpha)(1-\beta)>0$ gives strictness
for the second. When $s=0$ the two values are one and zero.
\end{proof}

\begin{corollary}\label{cor:two-singular-midpoint}
For $\lambda=1/2$ and distinct singular values $1,s$, the optimal
squared quotient is $\max\{1+s^2,4s\}/(1+s)^2$. The four-cycle gives
the larger value when $0\le s<2-\sqrt3$, and the small-rotation
limit gives the larger value when $2-\sqrt3<s<1$. At $s=2-\sqrt3$
the two agree.
\end{corollary}

\begin{proof}
Insert $\alpha=\beta=\sqrt s$ in
Theorem~\ref{thm:two-singular-values} and compare $1+s^2$ with $4s$.
\end{proof}

Since a matrix with a single singular value is normal, expansion
requires at least three distinct singular values, with zero counted
when the matrix is singular. The shifts $(1,\sqrt x,0)$ and
$(0,1,2^{1/4},1)$ in Corollary~\ref{cor:least-rank} each attain this
minimum at the same time as the corresponding dimension and rank
thresholds.

\section{From weighted cycles to paths}\label{sec:cyclic}

The three-dimensional examples above suggest looking for extremisers among
weighted cyclic shifts. Sections~\ref{sec:cyclic}--\ref{sec:consequences} concern $\lambda=1/2$.
Proposition~\ref{prop:cyclic-formulas} shows that one Aluthge step
replaces the sequence of squared weights $(p_i^2)$ by $(p_i p_{i+1})$.
To compare their successive differences, write
\[
 D_n(p)=\sum_{i=1}^n(p_i^2-p_{i-1}^2)^2,
 \qquad
 N_n(p)=\sum_{i=1}^n p_i^2(p_{i+1}-p_{i-1})^2.
\]
Each \emph{edge} $(i-1,i)$ of the cycle joins consecutive indices
modulo $n$ and contributes $(p_i^2-p_{i-1}^2)^2$ to $D_n$.
Thus $D_n$ is positive exactly when the nonnegative weight vector $p$
is nonconstant. Since both sums are homogeneous of degree four,
\[
 \mathcal R_n(p)^2=\frac{N_n(p)}{D_n(p)},\qquad
 \Gamma_n=\sup_{\substack{p\in\R_+^n\\D_n(p)>0}}\mathcal R_n(p)
\]
give a scale-invariant quotient and the optimal constant for cyclic
shifts of size $n$. In particular,
\begin{equation}\label{eq:Gamma-le-C}
 \Gamma_n\le C_{1/2,n}\le C_{1/2}.
\end{equation}

\subsection{Cutting a cycle at a zero weight}\label{sec:blocks}

Proposition~\ref{prop:polar-translation} suggests subtracting the
smallest weight of a cycle. The resulting zero allows us to cut the
cycle there because its summand in $N_n$ vanishes regardless of its
two neighbours. In $D_n$, each edge incident to this zero still
contributes the fourth power of the adjacent weight.

A \emph{path of length $m$} is a list of $m$ nonnegative weights
$x=(x_1,\ldots,x_m)$ with the boundary convention $x_0=x_{m+1}=0$.
Its end weights are $x_1$ and $x_m$. The two incident boundary edges
are included when measuring variation, so the path forms are
\[
 N_m^{\mathrm{path}}(x)
 =
 \sum_{i=1}^m x_i^2(x_{i+1}-x_{i-1})^2,
 \qquad
 D_m^{\mathrm{path}}(x)
 =
 \sum_{i=1}^{m+1}(x_i^2-x_{i-1}^2)^2.
\]
For $x\ne0$ one has $D_m^{\mathrm{path}}(x)>0$, and we write
$\mathcal R_{\mathrm{path}}(x)^2
=N_m^{\mathrm{path}}(x)/D_m^{\mathrm{path}}(x)$. The \emph{path constant}
is
\[
 B_m
 =
 \sup_{x\in\R_+^m\setminus\{0\}}\mathcal R_{\mathrm{path}}(x).
\]

\begin{lemma}\label{lem:path-monotone}
Every $B_m$ is attained and $B_{m+1}\ge B_m$.
\end{lemma}

\begin{proof}
Homogeneity allows us to restrict the quotient to the compact set
$\sum_i x_i^2=1$, where its denominator is positive.
Appending a zero to any maximiser leaves both path sums unchanged
and therefore gives $B_{m+1}\ge B_m$.
\end{proof}

With several zero weights, cutting at each one gives a collection
of paths. Their squared quotients combine with coefficients determined
by their respective denominators.

\begin{theorem}[Block decomposition]\label{thm:block-decomposition}
Let $p\in\R_+^n\setminus\{0\}$ contain at least one zero, and let
$x^{(1)},\dots,x^{(r)}$ be the maximal blocks of consecutive positive
coordinates of $p$. Then
\[
 N_n(p)=\sum_{j=1}^rN^{\mathrm{path}}(x^{(j)}),
 \qquad
 D_n(p)=\sum_{j=1}^rD^{\mathrm{path}}(x^{(j)}),
\]
and consequently
\[
 \mathcal R_n(p)^2
 =
 \frac{\sum_jD^{\mathrm{path}}(x^{(j)})
             \mathcal R_{\mathrm{path}}(x^{(j)})^2}
      {\sum_jD^{\mathrm{path}}(x^{(j)})}.
\]
In particular
\[
 \sup_{\substack{p\in\R_+^n\setminus\{0\}\\p\text{ contains a zero}}}
 \mathcal R_n(p)
 =
 B_{n-1}.
\]
\end{theorem}

\begin{proof}
In $N_n$ the summands indexed by a zero vanish. Within a positive
block the neighbouring weights are those of the corresponding path,
including its zero boundary values. In $D_n$ each edge inside the
block contributes once. The two edges from a block to its
zero neighbours contribute the fourth powers of its end weights, and
edges between two zeros contribute nothing. Thus the cyclic sums split
as asserted, and division gives the weighted average since all the block
denominators are positive.

Each block has length at most $n-1$, so Lemma \ref{lem:path-monotone}
bounds the weighted average by $B_{n-1}^2$. Conversely, a path of length
$n-1$ becomes a cyclic configuration of size $n$ with the same numerator
and the same denominator once one zero is adjoined.
\end{proof}

The same decomposition controls what happens at the boundary when we
optimise over paths. A vanishing coordinate leaves only shorter
positive blocks, so a strict increase from $B_{m-1}$ to $B_m$ forces
every maximising path of length $m$ to be positive.

\begin{corollary}\label{cor:path-blocks}
Let $m\ge2$ and let $x\in\R_+^m\setminus\{0\}$ contain at least one zero.
Then $\mathcal R_{\mathrm{path}}(x)^2$ is a convex combination of the
squared quotients of the maximal positive blocks of $x$, which are paths
of length at most $m-1$. In particular
$\mathcal R_{\mathrm{path}}(x)\le B_{m-1}$.
\end{corollary}

\begin{proof}
Appending a zero converts $x$ into a cycle with the same two sums.
Its positive blocks are exactly those of $x$ and have length at most
$m-1$, so Theorem~\ref{thm:block-decomposition} gives the claim.
\end{proof}

\begin{corollary}\label{cor:B-le-C}
For every $m\ge1$ one has $B_m\le C_{1/2}$.
\end{corollary}

\begin{proof}
By Theorem \ref{thm:block-decomposition}, $B_m\le\Gamma_{m+1}$, and
\eqref{eq:Gamma-le-C} gives $\Gamma_{m+1}\le C_{1/2}$.
\end{proof}

\subsection{The optimum at each size}

It remains to compare a positive cycle with the paths just obtained.
Here the translation inequality is strict, so it also tells us
which cycles can attain the optimum.

\begin{theorem}[Cycles reduce to paths at each size]\label{cor:cycles-paths}
For every $n\ge2$ one has $\Gamma_n=B_{n-1}$. If $n\ge3$, every
maximising cycle has a zero weight, and the maximisers are precisely
the cyclic rotations of maximising paths of length $n-1$ with a zero
appended.
\end{theorem}

\begin{proof}
When $n=2$ both $N_2$ and the one-weight path numerator vanish.
For $n\ge3$, the path $(1,1)$ has quotient one, and hence
$B_{n-1}\ge1$ by Lemma~\ref{lem:path-monotone}. The largest quotient
among cycles with a zero is $B_{n-1}$ by
Theorem~\ref{thm:block-decomposition}. To rule out a positive
nonconstant cycle $p$, set $t=\min_i p_i$. Applying
Proposition~\ref{prop:polar-translation} to the diagonal polar factor
with entries $p_i-t$ gives
\[
 \mathcal R_n(p)^2<\max\{1,\mathcal R_n(p-t\mathbf1)^2\}
                       \le B_{n-1}^2 .
\]
Thus every maximising cycle has a zero, and cutting at any such zero
recovers a path of length $n-1$ with the same quotient. Conversely,
appending a zero to any maximising path attains $\Gamma_n$.
\end{proof}

\begin{proposition}\label{prop:B-infinity}
The limit $B_\infty=\lim_{m\to\infty} B_m$ exists and satisfies
$B_\infty=\sup_{n\ge2}\Gamma_n$.
\end{proposition}

\begin{proof}
The path constants are nondecreasing by Lemma~\ref{lem:path-monotone}
and bounded by $C_{1/2}$ by Corollary~\ref{cor:B-le-C}.
Theorem~\ref{cor:cycles-paths} identifies their supremum.
\end{proof}

\subsection{A local quartic energy}

To compute a particular $B_m$, we seek a path that attains the largest
quotient. A candidate gives a lower bound by substitution. For the
matching upper bound, write
\[
 P_{q,m}(x)=\tfrac12\bigl(qD_m^{\mathrm{path}}(x)-N_m^{\mathrm{path}}(x)\bigr).
\]
We call this quartic the \emph{energy} at $q$. If $q$ is the squared
quotient of the candidate, optimality is equivalent to nonnegativity
of the energy on every path. The expansion below shows exactly which
weights interact, a fact we shall use to minimise over the two
end weights independently.

\begin{lemma}\label{lem:local-energy}
With the convention $x_0=x_{m+1}=0$,
\[
 P_{q,m}(x)
 =
 q\sum_{i=1}^m x_i^4
 -(q+1)\sum_{i=1}^{m-1}x_i^2x_{i+1}^2
 +\sum_{i=2}^{m-1}x_{i-1}x_i^2x_{i+1}.
\]
Consequently 
\( 
 B_m^2
 =
 \min\{q\ge0:P_{q,m}(x)\ge0\text{ for every }x\in\R_+^m\}.
\) 
\end{lemma}

\begin{proof}
Expanding the two quartic forms gives
\[
 D_m^{\mathrm{path}}
 =
 2\sum_{i=1}^m x_i^4
 -2\sum_{i=1}^{m-1}x_i^2x_{i+1}^2,
 \qquad
 N_m^{\mathrm{path}}
 =
 2\sum_{i=1}^{m-1}x_i^2x_{i+1}^2
 -2\sum_{i=2}^{m-1}x_{i-1}x_i^2x_{i+1},
\]
and their difference gives the asserted local expression.
Since $D_m^{\mathrm{path}}(x)>0$ for every nonzero $x$,
$P_{q,m}$ is nonnegative on all paths exactly when $q\ge B_m^2$.
\end{proof}

\section{The three- and four-cycle optima}\label{sec:small-cyclic}

Theorem~\ref{cor:cycles-paths} reduces the first cycle optima to paths
with at most three weights. A single weight gives $B_1=0$, since its
two neighbours are zero. With two weights the quotient can reach one,
and a third weight allows it to exceed one.

\begin{proposition}\label{prop:B2}
One has $B_2=1$, with equality precisely for the paths proportional to
$(1,1)$.
\end{proposition}

\begin{proof}
For $x=(a,b)$,
\(
 N_2^{\mathrm{path}}=2a^2b^2\) and \(
 D_2^{\mathrm{path}}=2(a^4+b^4-a^2b^2),
\)
so $D_2^{\mathrm{path}}-N_2^{\mathrm{path}}=2(a^2-b^2)^2$.
\end{proof}

\begin{theorem}\label{thm:Gamma3}
One has $\Gamma_3=1$. Among configurations with $D_3(p)>0$, equality
occurs precisely at the permutations of $(0,t,t)$ with $t>0$.
\end{theorem}

\begin{proof}
By Theorem~\ref{cor:cycles-paths}, $\Gamma_3=B_2$ and every extremal
cycle is obtained by appending a zero to an extremal two-term path.
Proposition~\ref{prop:B2} gives the value and equality cases.
\end{proof}

\begin{theorem}\label{thm:Gamma4}
One has
\[
 \Gamma_4=B_3=\sqrt{(1+\sqrt2)/2}.
\]
Up to positive scaling and cyclic rotation, the unique maximising
cycle is $(0,1,2^{1/4},1)$.
\end{theorem}

\begin{proof}
By Theorem~\ref{cor:cycles-paths} it suffices to treat a path
$(a,b,c)$. To separate the choice of its two end weights from
their common scale, write $s=a^2+c^2$, $r=ac$ and $v=b^2$.
For fixed $s$ the product $r$ ranges from $0$, when one end weight
vanishes, to $s/2$, when the two end weights coincide. The path forms
then become
\[
 \tfrac12 N^{\mathrm{path}}_3=v(s-r),\qquad
 \tfrac12 D^{\mathrm{path}}_3=s^2+v^2-sv-2r^2.
\]
At $r=s/2$ and $s,v>0$ the squared quotient is
$sv/(s^2+2v^2-2sv)$. The inequality $s^2+2v^2\ge2\sqrt2\,sv$ gives
its maximum $q=(1+\sqrt2)/2$, attained when $v=s/\sqrt2$.

To see why unequal end weights cannot give a larger value, fix $s,v$
and view the energy $P_{q,3}$ as a function $h(r)$ of $r=ac$.
This function is strictly concave, and its values at the ends of the
interval are
\[
 h(0)=q(s-v)^2+(q-1)sv,\qquad
 h(s/2)=q(v-s/\sqrt2)^2 ,
\]
where $q(\sqrt2-1)=1/2$ gives the second identity. Concavity now
gives $h(r)\ge0$ throughout the interval. Equality for a nonzero path
requires $s,v>0$, since otherwise the numerator vanishes. In that case
$h(0)>0$, so $r=s/2$ and $v=s/\sqrt2$, which means exactly that
$a=c>0$ and $b=2^{1/4}a$. Appending a zero gives the stated cycle.
\end{proof}

Zhang's four-weight family $(\varepsilon,1,s,1)$ already yields this
value in the limit $\varepsilon\downarrow0$ when $s=2^{1/4}$
\cite[Theorem~3.2]{ZhangPreprint}. The calculation above proves that
this limit is optimal over all four-cycles and identifies every
maximiser.

\section{The five-cycle optimum}\label{sec:B4}

For a path $(a,b,c,d)$, the energy contains no term involving both
$a$ and $d$. Once the two middle weights $b,c$ are fixed we can
therefore minimise over each end weight separately. Homogeneity then
leaves just the ratio $z=c/b$, which becomes $1/z$ when we reverse the
path. This symmetry suggests a candidate with $z=1$. To show that it
is optimal, we compare the energy of the candidate with the minimum at
each $z$.

\subsection{Minimising over an end weight}

By Lemma~\ref{lem:local-energy}, the bound $B_4^2\le q$ is equivalent
to nonnegativity of the quartic
\[
 P_{q,4}(a,b,c,d)
 =
 q(a^4+b^4+c^4+d^4)
 -(q+1)(a^2b^2+b^2c^2+c^2d^2)+ab^2c+bc^2d.
\]
Assume that $b,c>0$ and write $r=a/b$, $s=d/c$ and $z=c/b$.
The terms involving $a$, after division by $b^4$, become
$qr^4-(q+1)r^2+zr$. Those involving $d$ have the same form with
$s$ and $1/z$, multiplied by $z^4$. This motivates the function
\[
 \mu_q(z)=\min_{r\ge0}\bigl(qr^4-(q+1)r^2+zr\bigr),
 \qquad q>1,\quad z\ge0.
\]
The quartic tends to infinity as $r\to\infty$ and vanishes at $r=0$,
so the minimum is attained and is nonpositive. We shall need to know
both when a zero end weight attains the minimum and how the minimum
varies when the optimal end weight is positive.

\begin{lemma}\label{lem:mu-properties}
Write $\eta=q+1$ and $z_c(q)=2\eta^{3/2}/(3\sqrt{3q})$.
The function $\mu_q$ is nondecreasing and concave, with
$\mu_q(0)=-\eta^2/(4q)$. For $z\ge z_c(q)$ its value is zero.
For $0<z<z_c(q)$ the unique minimiser $\rho(z)$ is the larger positive
solution of
\[
 z=2\rho(\eta-2q\rho^2),\qquad
 \frac{\eta}{3q}<\rho^2<\frac{\eta}{2q}.
\]
On this interval, called the \emph{active branch}, $\mu_q$ is real
analytic and
\[
 \mu_q(z)=\eta\rho^2-3q\rho^4<0,\qquad
 \mu_q'(z)=\rho,\qquad
 \mu_q''(z)=\frac{1}{2\eta-12q\rho^2}\ge-\frac{1}{2\eta}.
\]
\end{lemma}

\begin{proof}
For fixed $r$ the quartic is affine and nondecreasing in $z$.
Taking the infimum preserves monotonicity and gives concavity.
At $z=0$, minimisation in $r^2$ yields the stated value.
Since $r=0$ gives zero, the minimum equals zero precisely when
$z\ge\max_{r\ge0}(\eta r-qr^3)=z_c(q)$.

For $0<z<z_c(q)$ the minimum is negative. At a positive critical
point the derivative equation is $z=2r(\eta-2qr^2)$, and the value
of the quartic there is $\eta r^2-3qr^4$. A negative value
therefore requires $r^2>\eta/(3q)$, while $z>0$ gives
$r^2<\eta/(2q)$. On this range the right-hand side of the derivative
equation is strictly decreasing. This identifies the minimiser uniquely
and gives its analyticity by the implicit function theorem.
Differentiating its value gives $\mu_q'=\rho$ and then
$\mu_q''=(2\eta-12q\rho^2)^{-1}$. The lower bound follows from
$\rho^2>\eta/(3q)$.
\end{proof}

For a fixed ratio $z>0$, the minimum over both end weights is therefore
\begin{equation}\label{eq:G}
 G_q(z)=\min_{a,d\ge0}P_{q,4}(a,1,z,d)
       =q(1+z^4)-(q+1)z^2+\mu_q(z)+z^4\mu_q(1/z).
\end{equation}
Reversing the path and rescaling its second weight to one gives
\begin{equation}\label{eq:G-sym}
 G_q(z)=z^4G_q(1/z).
\end{equation}
It is useful to collect the terms contributed by a weight $u$ adjacent
to a unit weight after minimising over the end weight on its other side.
For $u>0$ set
\begin{equation}\label{eq:path-phi}
 \varphi_q(u)=qu^4-(q+1)u^2+u^4\mu_q(1/u),\qquad
 u_c(q)=1/z_c(q).
\end{equation}
Thus $G_q(z)=q+\varphi_q(z)+\mu_q(z)$, and for $u>u_c(q)$ the
minimum in $\mu_q(1/u)$ is attained at a unique positive end weight.
The curvature of $\varphi_q$ on this interval will give strict
convexity of $G_q$ where both minima are negative. The same estimate
will also control the interaction between the two neighbours of the
middle weight on a five-weight path.

\begin{lemma}\label{lem:active-convexity}
If $1<q\le4/3$ and $u>u_c(q)$, then $\varphi_q''(u)>1$.
\end{lemma}

\begin{proof}
Put $\eta=q+1$, $z=1/u$ and $\rho=\rho(z)$. Differentiating
\eqref{eq:path-phi} twice gives
\[
 \varphi_q''(u)
 =12qu^2-2\eta+12u^2\mu_q(z)-6u\rho+\mu_q''(z).
\]
Set $t=q\rho^2/\eta$. Lemma~\ref{lem:mu-properties} gives
$1/3<t<1/2$ and $u=[2\rho(\eta-2q\rho^2)]^{-1}$. Substitution yields
\[
 \varphi_q''(u)-1
 =
 \frac{3(q^2-\eta^2t^2)}{\eta^3t(1-2t)^2}
 -(2\eta+1)+\frac{1}{2\eta(1-6t)}.
\]
Since $\eta\le2q$, the first term is at least
$3q^2(1+2t)/(\eta^3t(1-2t))$. On $[1/3,1/2)$ the numerator
$1+2t$ is at least $5/3$, and $t(1-2t)$ is decreasing from $1/9$.
Also $1/(1-6t)>-1$. Consequently
\[
 \varphi_q''(u)-1>
 \frac{45q^2}{\eta^3}-(2\eta+1)-\frac{1}{2\eta}.
\]
To see that the right-hand side is positive, multiply it by
$2\eta^3$ and write $q=1+h$. The resulting polynomial is
$6+24h-19h^2-34h^3-4h^4$. It is concave on $[0,1/3]$ and has
endpoint values $6$ and $857/81$.
\end{proof}

\subsection{The extremal path}

We can now seek a candidate with equal middle weights. At $z=1$ the
two end weights minimise the same function, which leads to the
symmetric paths $(t,1,1,t)$. Their squared quotient is
\[
 R(t)^2=\frac{1-2t+2t^2}{1-2t^2+2t^4}.
\]
Its derivative has numerator $-2p_0(t)$, where
$p_0(t)=4t^5-6t^4+4t^3+2t^2-4t+1$.
Let $t_0$ be the unique root of $p_0$ in $(4/5,81/100)$, and put
$q_0=R(t_0)^2$. Appendix~\ref{app:q0} isolates this root, verifies
$2523/2000<q_0<1577/1250$, and gives the equivalent equation
\[
 8q_0^5-72q_0^4+108q_0^3-36q_0^2+q_0-4=0.
\]

\begin{theorem}\label{thm:B4}
One has
\[
 \Gamma_5=B_4=\sqrt{q_0}=1.1231911881\ldots .
\]
The maximising paths are the positive multiples of $(t_0,1,1,t_0)$,
where $t_0=0.8066374550\ldots$. Up to positive scaling and cyclic
rotation, the unique maximising five-cycle is $(0,t_0,1,1,t_0)$.
\end{theorem}

\begin{proof}
The displayed path gives the lower bound. For the upper bound put
$q=q_0$. Every nonzero path containing a zero has squared quotient at
most $B_3^2=(1+\sqrt2)/2<q$, by Corollary~\ref{cor:path-blocks}.
For positive middle weights it thus suffices to show $G_q(z)\ge0$,
with equality only at $z=1$. By \eqref{eq:G-sym} we may take $z\ge1$.

Appendix~\ref{app:q0} gives $1<z_c(q)$ and identifies $t_0$ as
the unique minimiser for $\mu_q(1)$. In particular,
\begin{equation}\label{eq:G-at-one}
 \mu_q(1)=(1-q)/2,\qquad G_q(1)=0.
\end{equation}
For $1\le z<z_c(q)$ both $z$ and $1/z$ lie on the active branch.
Since $q<4/3$, the two curvature bounds give
\[
 G_q''(z)=\varphi_q''(z)+\mu_q''(z)
 >1-\frac{1}{2(q+1)}>0.
\]
Differentiating \eqref{eq:G-sym} at $1$ yields $2G_q'(1)=4G_q(1)=0$.
Strict convexity therefore gives $G_q(z)>0$ for $1<z<z_c(q)$.

For $z\ge z_c(q)$, the minimum defining $\mu_q(z)$ is attained at
zero. We may thus realise $G_q(z)$ on a path $(0,1,z,d)$ by choosing
a minimising end weight $d$. Since its squared quotient is at most
$B_3^2<q$, the energy is strictly positive for every $z\ge z_c(q)$,
including the threshold itself.

We have proved the upper bound and equality forces $z=1$. Both end weights
therefore equal the unique minimiser $t_0$. The cycle characterisation
follows from Theorem~\ref{cor:cycles-paths}.
\end{proof}

\section{The six-cycle optimum}\label{sec:B5}

A five-weight path with positive middle weight can be rescaled to
$(a,u,1,v,e)$. Its end weights can again be minimised independently,
but the two remaining variables $u,v$ now occur together in the term
$uv$. Where both optimal end
weights are positive, Lemma~\ref{lem:active-convexity} will give strict
convexity of the reduced energy in the pair $(u,v)$.

\subsection{Reduction to the two neighbouring weights}

Recall $\varphi_q$ and $u_c(q)$ from \eqref{eq:path-phi}, and define
\begin{equation}\label{eq:Phi}
 \Phi_q(u,v)=q+\varphi_q(u)+\varphi_q(v)+uv,\qquad u,v>0.
\end{equation}
We call $u$ active if $u>u_c(q)$ and inactive otherwise, according as
the minimum defining $\mu_q(1/u)$ is negative or zero.

\begin{proposition}\label{prop:B5-reduction}
For $q>1$ and $u,v>0$,
\[
 \Phi_q(u,v)=\min_{a,e\ge0}P_{q,5}(a,u,1,v,e).
\]
Consequently $P_{q,5}$ is nonnegative on $\R_+^5$ if and only if
$\Phi_q$ is nonnegative for $u,v>0$ and $P_{q,5}$ is nonnegative
on paths containing a zero.
\end{proposition}

\begin{proof}
The terms containing $a$ are $qa^4-(q+1)a^2u^2+au^2$. Writing
$a=ur$ gives the minimum $u^4\mu_q(1/u)$. At the other end the
minimum is $v^4\mu_q(1/v)$. The remaining terms are
$q+q(u^4+v^4)-(q+1)(u^2+v^2)+uv$, as required.
Homogeneity allows every strictly positive path to be normalised in
this way.
\end{proof}

\subsection{The extremal path}

On the square where both $u$ and $v$ are active the Hessian of
$\Phi_q$ has diagonal entries $\varphi_q''(u),\varphi_q''(v)$ and
off-diagonal entries $1$. For $1<q\le4/3$ it is positive definite
by Lemma~\ref{lem:active-convexity}. Thus there is at most one
critical point in this square, and symmetry under interchange of
$u$ and $v$ forces such a point to have $u=v$. This leads us to
search among the paths $(a,b,1,b,a)$. We denote their squared midpoint
quotient by $Q(a,b)$, so that
\[
 Q(a,b)=\frac{b^2(2a^2-2a+1)}
 {2a^4-2a^2b^2+2b^4-2b^2+1}.
\]
For $a,b>0$ the equation $\partial_bQ=0$ gives $b^4=a^4+1/2$.
The next lemma records the algebraic data obtained from the remaining
stationarity equation.

\begin{lemma}\label{lem:B5-algebra}
The polynomial
\[
 p_5(X)=6X^8-20X^7+10X^6+20X^5-27X^4+6X^3+9X^2-6X+1
\]
has a unique root $a_5$ in $(3/4,4/5)$. Set
$b_5=(a_5^4+1/2)^{1/4}$ and $q_5=Q(a_5,b_5)$.
\begin{enumerate}
\item[\upshape(i)] $(a_5,b_5)$ is an interior critical point of $Q$.
\item[\upshape(ii)] $q_5$ is the unique root in $(1.2783,1.2784)$ of
\[
 \Pi_5(Y)=192Y^8-1856Y^7+3376Y^6-1104Y^5-1212Y^4+544Y^3+64Y^2+12Y+1.
\]
\item[\upshape(iii)] One has $a_5=0.7618096769\ldots$,
$b_5=0.9564379770\ldots$ and $q_5=1.2783024418\ldots$.
\end{enumerate}
Both coordinates of $(b_5,b_5)$ are active at $q=q_5$, and
\[
 \Phi_{q_5}(b_5,b_5)=0,\qquad \nabla\Phi_{q_5}(b_5,b_5)=0.
\]
\end{lemma}

\begin{proof}
Appendix~\ref{app:q5} derives the polynomial equations, isolates
their roots and verifies that the minimisations over the end weights preserve
the critical point.
\end{proof}

\begin{theorem}\label{thm:B5}
One has
\[
 \Gamma_6=B_5=\sqrt{q_5}=1.1306203792\ldots .
\]
The maximising paths are the positive multiples of $(a_5,b_5,1,b_5,a_5)$.
Up to positive scaling and cyclic rotation, the unique maximising
six-cycle is $(0,a_5,b_5,1,b_5,a_5)$.
\end{theorem}

\begin{proof}
The displayed path attains $q_5$ as its squared quotient. Set $q=q_5$.
For any nonzero five-weight path containing a zero, Corollary~\ref{cor:path-blocks}
bounds the squared quotient by $B_4^2=q_0<q$, so $P_{q,5}$ is strictly
positive there.

Suppose that one of $u,v$ is inactive. The minimum in the corresponding
end-weight problem is then attained at zero, including when that variable
equals $u_c(q)$. Choose a minimiser for the other end weight.
By Proposition~\ref{prop:B5-reduction}, $\Phi_q(u,v)$ is the quartic
of the resulting path, whose middle weight is $1$ and which contains
a zero. The preceding strict bound gives $\Phi_q(u,v)>0$.

If both variables are active, then $(u,v)$ lies in the convex square
$(u_c(q),\infty)^2$. As $q<4/3$, the Hessian calculation above shows
that $\Phi_q$ is strictly convex there. By Lemma~\ref{lem:B5-algebra},
its critical point $(b_5,b_5)$ has value zero, so this is its unique
minimum. Proposition~\ref{prop:B5-reduction} now gives $B_5^2\le q$.
At $(b_5,b_5)$ the two end weights are uniquely determined, and
the displayed path attains equality. Appending a zero and applying
Theorem~\ref{cor:cycles-paths} gives the six-cycle characterisation.
\end{proof}

For both five- and six-cycles the sharp value can also be approached
by invertible shifts. Replacing the zero in either maximising profile
by $\varepsilon>0$ gives positive weights, and the quotient tends to
the optimum as $\varepsilon\downarrow0$ because its denominator is
positive at the limiting cycle. The exact calculations therefore give
the first terms of the sequence $B_m$. To bound its limit we next compare
the terms in the numerator and denominator directly on cycles of arbitrary
size.

\section{Monotone paths and bounds in all sizes}\label{sec:shiftbounds}

The exact profiles for $B_4$ and $B_5$ suggest two questions about
longer paths. Does every additional weight permit a genuine improvement,
and does symmetry survive when the length is free? Both questions
can be approached by inserting a repeated weight at a local extremum.

\subsection{Increasing paths and the limit over all sizes}

A longer path can use a maximum of a shorter one to increase the
quotient. The modification depends on whether the maximum is isolated
or belongs to a string of equal weights.

\begin{proposition}\label{prop:strict-path-growth}
For every $m\ge1$ one has $B_m<B_{m+1}<B_\infty$.
Every maximising path is positive, and every maximising cycle of size
$n\ge3$ has exactly one zero weight.
\end{proposition}

\begin{proof}
Take a maximising path of length $m$, with zero boundary values.
If a maximum $b>0$ has neighbours $a,c<b$, duplicate $b$. The denominator
is unchanged, while in the numerator $b^2(c-a)^2$ is replaced by
$b^2((b-a)^2+(c-b)^2)$, an increase of $2b^2(b-a)(b-c)>0$.

Otherwise take the first two weights in a maximal string of equal
maxima, so that the local weights are $a,b,b,c$ with $a<b$ and $c\le b$.
Insert $b+\varepsilon$ between the two copies of $b$. The changes in
the path numerator and denominator are
\[
 \delta N=2b^2(2b-a-c)\varepsilon+2b^2\varepsilon^2,
 \qquad \delta D=2\bigl((b+\varepsilon)^2-b^2\bigr)^2 .
\]
The linear coefficient in $\delta N$ is positive, whereas
$\delta D=O(\varepsilon^2)$, so the quotient increases for all
sufficiently small $\varepsilon>0$. This proves strict growth and hence
$B_m<B_\infty$ at every finite length. Corollary~\ref{cor:path-blocks}
now excludes an internal or end weight equal to zero in a maximising
path, and Theorem~\ref{cor:cycles-paths} gives the assertion for cycles.
\end{proof}

For the supremum over all sizes one can also remove changes of direction.
Given $0=x_0\le x_1\le\cdots\le x_k=1$, let $d_i=x_i-x_{i-1}$ and set
\[
 H_k(x)=
 \frac{\displaystyle\sum_{i=1}^{k-1}x_i^2(d_i+d_{i+1})^2+x_k^2d_k^2}
      {\displaystyle\sum_{i=1}^k(x_i^2-x_{i-1}^2)^2}.
\]
This is the squared quotient of the cycle obtained by following the
weights from $0$ to $1$ and back, counting the two turning weights twice.

\begin{theorem}\label{thm:monotone-paths}
One has $B_\infty^2=\sup_{k\ge1}\sup_{0=x_0\le\cdots\le x_k=1}H_k(x)$.
\end{theorem}

\begin{proof}
On a nonconstant cycle $p$ write $e_i=p_i-p_{i-1}$. In
$N_n=\sum_i p_i^2(e_i+e_{i+1})^2$, discard the negative cross term
$2p_i^2e_ie_{i+1}$ wherever $e_i$ and $e_{i+1}$ have opposite signs.
The resulting numerator and the original denominator split over maximal
runs of consecutive nonzero differences of the same sign. For each run,
joining its list of weights $(y_0,\ldots,y_j)$ to its reverse gives
a cycle with twice the numerator and denominator assigned to the run.
Indeed each end weight contributes its square times the square of its
one incident difference, and each interior weight retains its original
summand. Thus at least one reflected run has squared quotient at least
$\mathcal R_n(p)^2$.

Since $H_1(0,1)=1$, it suffices to treat a reflected run with quotient
greater than one. Read its weights in increasing order. If its minimum
is positive, subtracting it increases the quotient by
Proposition~\ref{prop:polar-translation}. Scaling the resulting maximum
to one gives exactly $H_j$, and conversely every $H_k$ is realised by
the reflected cycle described above.
\end{proof}

\begin{corollary}\label{cor:half-line}
Let $x_0=0$ and let $(x_i)_{i\ge0}$ be nondecreasing with limit $1$.
Then $B_\infty^2$ is the supremum, over all such sequences, of
\[
 \frac{\sum_{i\ge1}x_i^2(d_i+d_{i+1})^2}
      {\sum_{i\ge1}(x_i^2-x_{i-1}^2)^2},\qquad d_i=x_i-x_{i-1}.
\]
\end{corollary}

\begin{proof}
Both series converge since $0\le x_i\le1$ and $\sum_{i\ge1} d_i=1$.
Truncating at $k$ with $x_k>0$ and dividing the weights by $x_k$
preserves the finite quotient. Its terminal numerator term $x_k^2d_k^2$
tends to zero, so the finite quotients converge to the displayed ratio.
Conversely, extending a finite list by the constant $1$ preserves its
quotient. Theorem~\ref{thm:monotone-paths} now gives the equality of
suprema.
\end{proof}

\subsection{An integer lower bound and a local upper estimate}

A single symmetric path now gives a lower bound for $B_\infty$.
For an upper bound we compare the contribution of a single weight
to $N_n$ with the contributions of its two adjacent edges to $D_n$.

\begin{proposition}\label{prop:midpoint-shift-bounds}
Let $t$ be the positive root of $t^3+t=4$ and set
\[
 K=\frac{t^2}{1+(1+t)(1-t)^2}.
\]
Then
\[
 \sqrt{\frac{1\,498\,887\,401}{1\,164\,759\,626}}\ \le\ B_\infty
 =\sup_{n\ge2}\Gamma_n\ \le\ \sqrt K .
\]
The lower and upper endpoints are approximately $1.134400346$ and
$1.190510$, respectively.
\end{proposition}

\begin{proof}
For the lower bound, take the thirteen-cycle consisting of a zero,
the six weights
\[
 (265,335,358,366,369,370)
\]
and the same six weights in reverse order. The successive positive
increments $70,23,8,3,1$ are close to a geometric progression, giving
a path that rises rapidly near each end and levels off at its centre.
The midpoint formulas give
\[
 N_{13}=17\,986\,648\,812,\qquad D_{13}=13\,977\,115\,512.
\]
Reducing this fraction gives the stated lower bound. Cross-multiplication
gives $N_{13}/D_{13}>(709/625)^2$, so this cycle has quotient strictly
greater than $709/625=1.1344$.

For the upper bound, observe that an edge with weights $a,b\ge0$
contributes $(a+b)^2(a-b)^2$ to $D_n$. We assign the portion
$b(a+b)(a-b)^2$ to the endpoint with weight $b$ and the remaining
portion $a(a+b)(a-b)^2$ to the other endpoint. At a vertex of
weight $b$ with neighbours $a,c$, we are thus led to the inequality
\begin{equation}\label{eq:midpoint-local}
 b^2(c-a)^2
 \le K b\bigl((a+b)(a-b)^2+(b+c)(b-c)^2\bigr).
\end{equation}
It suffices to consider $b>0$ and $a\ne c$, since otherwise the
left-hand side is zero. Scaling gives $b=1$. If
$f(x)=(1+x)(1-x)^2$, the quotient to be bounded becomes
$(c-a)^2/(f(a)+f(c))$. Write $m=(a+c)/2$ and $h=|a-c|/2$, so
that $0<h\le m$. Expanding the cubic $f$ gives
\[
 \frac{(c-a)^2}{f(a)+f(c)}
 =\frac{2h^2}{f(m)+(3m-1)h^2}.
\]
For fixed $m$ this is nondecreasing in $h^2$, since the denominator
is positive and $f(m)\ge0$. At $h=m$ one outer weight is zero,
and the quotient is $s^2/(1+f(s))$ with $s=2m$. Its derivative
has the sign of $4-s-s^3$ for $s>0$, so its maximum is $K$.
The triple $(0,1,t)$ gives equality in \eqref{eq:midpoint-local}.
Summing that inequality over a cycle recovers each edge contribution
from its two portions and gives $N_n(p)\le K D_n(p)$.
Proposition~\ref{prop:B-infinity} now gives the upper bound.
\end{proof}

\section{Open questions for the usual transform}\label{sec:consequences}

With the parameter fixed at $\lambda=1/2$, the best constant for all
matrices and the best constant for cyclic shifts satisfy
\[
 1.1344 < B_\infty\le C_{1/2}\le\sqrt2,
 \qquad B_\infty\le\sqrt K .
\]
The local inequality of Proposition~\ref{prop:midpoint-shift-bounds}
uses the two neighbours of each weight. Extending its upper bound
to all matrices would require a comparison that also covers general
polar unitaries.

\begin{problem}
What is the exact value of $C_{1/2}$? Is $C_{1/2}=B_\infty$?
\end{problem}

The comparison between all matrices and cyclic shifts can already
be tested in size four. By Theorem~\ref{thm:Gamma4} a singular
weighted shift attains $\sqrt{(1+\sqrt2)/2}>1$ there.
Proposition~\ref{prop:polar-translation} reduces the supremum over
all four-dimensional matrices to singular matrices, and
Corollary~\ref{cor:least-rank} bounds the quotient by one in ranks
one and two. Thus any improvement over the best four-cycle would
also occur on a matrix of rank three.

\begin{problem}
Does $C_{1/2,4}=\Gamma_4=\sqrt{(1+\sqrt2)/2}$ hold?
\end{problem}

The maximising paths of lengths three, four and five are symmetric
under reversal. For length six, reflecting the three weights $(0.74795,0.94300,1)$
with the central weight repeated gives a quotient of approximately
$1.13308$. For length seven, the weights $(0.73266,0.92507,0.98574,1)$
followed by the first three in reverse order give approximately $1.13394$.

Proposition~\ref{prop:strict-path-growth} shows that every
finite path has quotient strictly below $B_\infty$. By
Corollary~\ref{cor:half-line}, the squared constant is the supremum
of a quotient over nondecreasing sequences with $x_0=0$ and
$x_i\to1$. A sequence attaining this supremum would therefore have
to approach its plateau through infinitely many positive increments.

\begin{problem}
Is the supremum in Corollary~\ref{cor:half-line} attained? If so, can
one identify a profile attaining it and use that profile to determine
the value of $B_\infty$?
\end{problem}

Suppose a maximiser exists and its weights are strictly increasing
beyond some index. Each weight sufficiently far along this tail can
then be varied in both directions, so the interior stationarity
equations hold there with $q=B_\infty^2$. Formally linearising these
equations about the limiting value $1$ by writing
$x_i=1+\varepsilon u_i$ gives
\[
 4q(2u_i-u_{i-1}-u_{i+1})
   -(2u_i-u_{i-2}-u_{i+2})=0 .
\]
Substitution of $u_i=r^i$ yields the characteristic polynomial
$(r-1)^2(r^2-(4q-2)r+1)$. For $q>1$ it has a root
$r_-(q)=2q-1-2\sqrt{q(q-1)}$ in $(0,1)$, which allows geometric
decay in the linearised equation.

Numerical searches without imposed symmetry gave a candidate quotient
of $1.134401901$ at length twelve, with ratios of successive gains
rising from $0.352925$ at length eight to $0.358385$ at length twelve.
If the subsequent gains retain the last ratio, the extrapolated limit
is $b\approx1.134405$, for which the spatial decay factor
$r_-(b^2)\approx0.35856$. Whether an extremal profile has this
asymptotic behaviour remains open.

\appendix

\section{Algebraic data for \texorpdfstring{$B_4$}{B4}}\label{app:q0}

Section~\ref{sec:B4} reduces the five-cycle problem to a symmetric
path $(t,1,1,t)$. We first identify its stationary parameter $t_0$ and
bound the corresponding squared quotient $q_0$. We then verify that
the same $t_0$ minimises the quartic obtained by varying either end
of the path with the middle weights held fixed. Write
\[
 p_0(t)=4t^5-6t^4+4t^3+2t^2-4t+1.
\]

\medskip
\noindent\emph{Isolation of $t_0$.} Write $p_0'(t)=4g(t)$, where
\(
 g(t)=5t^4-6t^3+3t^2+t-1,
 \qquad
 g'(t)=20t^3-18t^2+6t+1.
\) 
On the interval $[4/5,81/100]$ one has $g(4/5)=87/125>0$, while $g'$ is
positive there because $g'(4/5)=113/25>0$ and
$g''(t)=60t^2-36t+6$ has negative discriminant, hence is positive. Thus
$g>0$ and $p_0$ is strictly increasing on $[4/5,81/100]$. Since
\[
 p_0\Bigl(\frac45\Bigr)=-\frac{59}{3125}<0,
 \qquad
 p_0\Bigl(\frac{81}{100}\Bigr)=\frac{24686251}{2500000000}>0,
\]
the polynomial $p_0$ has a unique root $t_0$ in $(4/5,81/100)$.

A finer isolation follows from
\[
 p_0\Bigl(\frac{80663745}{10^8}\Bigr)<0
 <p_0\Bigl(\frac{80663746}{10^8}\Bigr).
\]
Hence $t_-<t_0<t_+$ with $t_-=80663745\cdot10^{-8}$ and
$t_+=80663746\cdot10^{-8}$. Put
\[
 N(t)=1-2t+2t^2,\qquad D(t)=1-2t^2+2t^4.
\]
Since $N'(t)=4t-2$ and $D'(t)=4t(2t^2-1)$, both increase on $[t_-,t_+]$, so
\[
 \frac{2523}{2000}
 <\frac{N(t_-)}{D(t_+)}
 <q_0=\frac{N(t_0)}{D(t_0)}
 <\frac{N(t_+)}{D(t_-)}
 <\frac{1577}{1250},
\]
the two outer inequalities being direct rational comparisons. This proves
the isolating bounds used in Section \ref{sec:B4}, in particular
$5/4<q_0<4/3$.

\medskip
\noindent\emph{The palindromic path.} For $R(t)^2=N(t)/D(t)$ one has
\[
 \frac{\dd}{\dd t}R(t)^2
 =
 -\frac{2p_0(t)}{D(t)^2},
\]
and $R(t)^2$ is precisely the squared quotient of the path $(t,1,1,t)$.
In particular $R(t_0)^2=q_0$, which is the value used in Theorem
\ref{thm:B4}.

\medskip
\noindent\emph{Algebraic characterisation of $q_0$.} Eliminating $t$
from the system $p_0(t)=0$, $qD(t)-N(t)=0$ gives
\[
 \operatorname{Res}_t\bigl(p_0(t),qD(t)-N(t)\bigr)
 =
 160\bigl(8q^5-72q^4+108q^3-36q^2+q-4\bigr).
\]
To see that the interval already obtained isolates $q_0$, denote this
quintic by $h$. Set $q=(1-w)(2523/2000)+w(1577/1250)$ with
$0\le w\le1$. In the expansion of $h'(q)$ in powers of $w$, its
constant coefficient plus all positive nonconstant coefficients is
less than $-51$. Hence $h$ decreases throughout the interval, which
contains its root $q_0$.

\medskip
\noindent\emph{The identities at $z=1$.} For $q(t)=N(t)/D(t)$, direct
simplification yields
\[
 \begin{aligned}
 4q(t)t^3-2\bigl(q(t)+1\bigr)t+1
 &=\frac{p_0(t)}{D(t)},\\
 \bigl(q(t)+1\bigr)t^2-3q(t)t^4-\frac{1-q(t)}2
 &=-\frac{t\,p_0(t)}{D(t)}.
 \end{aligned}
\]
The first identity shows that $t_0$ is a critical point of
\[
 r\longmapsto q_0r^4-(q_0+1)r^2+r,
\]
and the second that the corresponding critical value is
$(1-q_0)/2<0$. In particular $\mu_{q_0}(1)<0$, so
$1<z_c(q_0)$ by Lemma~\ref{lem:mu-properties}. At a positive critical
point $r$ the value of the quartic is $(q_0+1)r^2-3q_0r^4$. Its
negativity at $t_0$ gives $t_0^2>(q_0+1)/(3q_0)$, which selects the
unique minimising root in that lemma. Substitution in the formula
for $G_{q_0}$ now gives
\[
 \mu_{q_0}(1)=\frac{1-q_0}{2},
 \qquad
 G_{q_0}(1)=0.
\]

\section{Algebraic data for \texorpdfstring{$B_5$}{B5}}\label{app:q5}

For the six-cycle candidate the two free weights $a,b$ satisfy two
stationarity equations. We isolate the solution used in
Lemma~\ref{lem:B5-algebra}, distinguish the factors introduced by
elimination, and verify that the critical point survives the
minimisation over the two end weights. The first parameter is a root
of
\[
 p_5(X)
 =
 6X^8-20X^7+10X^6+20X^5-27X^4+6X^3+9X^2-6X+1.
\]

\medskip
\noindent\emph{Isolation of $a_5$ and $b_5$.} One computes
\[
 p_5\Bigl(\frac34\Bigr)=\frac{251}{32768}>0,
 \qquad
 p_5\Bigl(\frac45\Bigr)=-\frac{15559}{390625}<0.
\]
With $X=3/4+t/20$ and $0\le t\le1$,
\[
 \begin{aligned}
 p_5'(X)
 ={}&
 \frac{3}{80000000}t^7+\frac{7}{4000000}t^6
 -\frac{3}{3200000}t^5-\frac{59}{64000}t^4\\
 &-\frac{1923}{128000}t^3-\frac{477}{3200}t^2
 -\frac{3357}{5120}t-\frac{291}{512}.
 \end{aligned}
\]
The two positive coefficients sum to $143/80000000<1/500000$, whereas the
constant term alone equals $-291/512$, hence $p_5'<0$ on the whole
interval, and $p_5$ has a unique root $a_5$ in $(3/4,4/5)$. A finer
isolation follows from
\[
 p_5\Bigl(\frac{76180967}{10^8}\Bigr)>0
 >p_5\Bigl(\frac{76180968}{10^8}\Bigr),
\]
so that, writing $a_-=76180967\cdot10^{-8}$ and
$a_+=76180968\cdot10^{-8}$, we have $a_-<a_5<a_+$. Direct rational
comparison gives
\[
 \Bigl(\frac{95643797}{10^8}\Bigr)^4
 <a_-^4+\frac12,
 \qquad
 \Bigl(\frac{95643798}{10^8}\Bigr)^4
 >a_+^4+\frac12,
\]
whence $b_-<b_5<b_+$ with $b_-=95643797\cdot10^{-8}$ and
$b_+=95643798\cdot10^{-8}$.

\medskip
\noindent\emph{Criticality of $Q$.} Let $b^4=a^4+1/2$ and put
\[
 D(a,b)=2a^4-2a^2b^2+2b^4-2b^2+1,
 \qquad
 Q(a,b)=\frac{b^2(2a^2-2a+1)}{D(a,b)},
\]
so that $Q(a,b)$ is the squared quotient of the palindromic path
$(a,b,1,b,a)$. One computes
\[
 \frac{\partial Q}{\partial b}
 =
 \frac{2b(2a^2-2a+1)(2a^4-2b^4+1)}{D(a,b)^2},
\]
so the relation $b^4=a^4+1/2$ gives $\partial_bQ=0$. Also
\[
 \frac{\partial Q}{\partial a}
 =
 -\frac{2b^2E(a,b)}{D(a,b)^2},
\]
where
\[
 \begin{aligned}
 E(a,b)={}&4a^5-6a^4+4a^3+2a^2b^2-4ab^4\\
           &+2ab^2-2a+2b^4-2b^2+1 .
 \end{aligned}
\] 
Under $b^4=a^4+1/2$, define
\[
 R_\pm(a,b)
 =
 2a^4-2a^3\mp a^2b^2\mp ab^2+2a\pm b^2-1.
\]
Then
\[
 E(a,b)=-2R_+(a,b),
 \qquad
 p_5(a)=2R_+(a,b)R_-(a,b).
\]
For $3/4<a<4/5$ we have
\(
 R_-(a,b)
 =2a^4-2a^3+2a-1+b^2(a^2+a-1)>0.
\) 
Indeed $a^2+a-1>5/16$, since this expression is increasing and equals
$5/16$ at $a=3/4$, while $2a^4-2a^3+2a-1$ is increasing on the interval
and equals $37/128>0$ at $a=3/4$. Consequently $p_5(a_5)=0$ forces
$R_+(a_5,b_5)=0$, that is, $\partial_aQ(a_5,b_5)=0$. This proves part (i)
of Lemma \ref{lem:B5-algebra}.

\medskip
\noindent\emph{Algebraic characterisation of $q_5$.} Let $y=b_5^2$.
Eliminating $y$ from
\[
 y^2=a_5^4+\frac12,
 \qquad
 qD(a_5,b_5)=y(2a_5^2-2a_5+1)
\]
gives $\bigl(a_5^4+\frac12\bigr)S(a_5,q)=0$, where
\[
 \begin{aligned}
 S(X,Y)
 ={}&(12Y^2-8Y-4)X^4+(8Y+8)X^3\\
 &-(8Y^2+12Y+8)X^2+(8Y+4)X+4Y^2-4Y-1.
 \end{aligned}
\]
Since the prefactor is positive, $S(a_5,q_5)=0$. The resultant factors as
\(
 \operatorname{Res}_X\bigl(p_5(X),S(X,Y)\bigr)
 =
 272\,\Pi_5(Y)\,\widetilde\Pi_5(Y),
\) 
where
\[
 \begin{aligned}
 \widetilde\Pi_5(Y)
 ={}&254144Y^8-1452352Y^7+239408Y^6+1023408Y^5\\
 &+255876Y^4+10016Y^3-256Y^2+204Y+17.
 \end{aligned}
\]
Using $b_5^2=\sqrt{a_5^4+1/2}$, the denominator in the definition of
$q_5$ may be rewritten as
\[
 D(a,b)=4a^4-2(a^2+1)b^2+2,
\]
and the isolating bounds above give the rigorous estimate
\[
 \frac{b_-^2(2a_-^2-2a_-+1)}
 {4a_+^4-2(a_-^2+1)b_-^2+2}
 <q_5<
 \frac{b_+^2(2a_+^2-2a_++1)}
 {4a_-^4-2(a_+^2+1)b_+^2+2},
\]
where both denominators are positive. Rational comparison gives 
\(
 1.27830217<q_5<1.27830267,
\) 
so $q_5$ belongs to $(1.2783,1.2784)$. To distinguish the two factors
of the resultant, set $Y=1.2783+10^{-4}z$, $0\le z\le1$.
For each of $\widetilde\Pi_5(Y)$ and $\Pi_5'(Y)$, sum the constant
coefficient in $z$ and the positive nonconstant coefficients.
The resulting rational upper bounds are less than $-10^6$ and
$-1000$, respectively. The first excludes $\widetilde\Pi_5$ throughout
the interval, while the second shows that $\Pi_5$ decreases there.
Thus $q_5$ is the unique root of $\Pi_5$ in $(1.2783,1.2784)$, which is
part (ii) of Lemma~\ref{lem:B5-algebra}. Refining the same rational
bisections gives the decimals in part (iii).

\medskip
\noindent\emph{The reduced function at $(b_5,b_5)$.} By construction the
palindromic path
\( 
 x^{(5)}=(a_5,b_5,1,b_5,a_5)
\) 
satisfies $P_{q_5,5}(x^{(5)})=0$. Along the palindromic paths the
energy is a positive factor times $q_5-Q(a,b)$. The two stationarity
equations for $Q$ therefore give
$\partial_1P+\partial_5P=0$ and $\partial_2P+\partial_4P=0$,
where $P=P_{q_5,5}$ and all derivatives are taken at $x^{(5)}$.
Reversal makes the terms in each sum equal, so all four outer
derivatives vanish. Euler's identity $x\cdot\nabla P(x)=4P(x)$
then gives $\partial_3P=0$, since the middle coordinate is $1$.

Writing $r_5=a_5/b_5$, the isolating bounds give
\[
 r_5^2=\frac{a_5^2}{b_5^2}>\frac{a_-^2}{b_+^2}>\frac35,
\]
while $q_5>1.2783>5/4$ gives $3/5>(q_5+1)/(3q_5)$. The boundary critical
equation
\[
 4q_5r_5^3-2(q_5+1)r_5+\frac1{b_5}=0
\]
therefore shows that $r_5$ lies on the active branch and is the unique
positive local minimiser of the boundary quartic. Its value
$(q_5+1)r_5^2-3q_5r_5^4$ is negative, so it is the global minimiser. This
proves $b_5>u_c(q_5)$, that is, $(b_5,b_5)$ lies in the active--active
region. Near this point the optimal end weights are
$u\rho(1/u)$ and $v\rho(1/v)$, with $\rho$ analytic by
Lemma~\ref{lem:mu-properties}. Substitution and the chain rule thus give
\[
 \Phi_{q_5}(b_5,b_5)=0,
 \qquad
 \nabla\Phi_{q_5}(b_5,b_5)=0.
\]

\section{Optimisation at fixed size near the ends of the parameter interval}
\label{app:endpoint-limit}

Proposition~\ref{prop:fixed-matrix-endpoint} determines the largest
limit of $Q_\lambda(A)$ when the matrix is chosen before $\lambda$
tends to zero. To pass to $C_{\lambda,n}$ we must also control matrices
that vary with $\lambda$. Small singular values can then have intermediate limiting
$\lambda$th powers, as the example following
Proposition~\ref{prop:fixed-matrix-endpoint} illustrates. When the matrices
approach a normal matrix there is a second difficulty, since the
denominator also tends to zero.

Write $L_m=\sqrt{2(m-1)/m}$ for $m\ge2$ and set $L_1=1$.
For $n\ge3$ let $S_n$ denote the shift $A_{n-2}$ from
\eqref{eq:ramp-ratio}, normalised to have operator norm one.
Write $\mathcal O(S_n)=\{VS_nV^*:V\text{ unitary}\}$ and use
Frobenius distance to this orbit.

\begin{theorem}\label{thm:fixed-size-limit}
For every $n\ge2$ one has
\[
 \lim_{\lambda\downarrow0} C_{\lambda,n}
 =\lim_{\lambda\uparrow1} C_{\lambda,n}=L_n.
\]
If $n\ge3$, $\lambda_j\to0$ through $(0,1)$, and $A_j$ are nonnormal
matrices of size $n$ and operator norm one, then
$Q_{\lambda_j}(A_j)\to L_n$ if and only if both
\[
 \operatorname{dist}(A_j,\mathcal O(S_n))\longrightarrow0
 \qquad\text{and}\qquad
 s_{\min}(A_j)^{\lambda_j}\longrightarrow0 .
\]
Here $s_{\min}$ denotes the least singular value. At the other endpoint
the corresponding conditions involve $S_n^*$ and the exponent $1-\lambda_j$.
\end{theorem}

\subsection*{Compressing a matrix to a space containing its polar support}

Write $d(A)=\|[A^*,A]\|_{\mathrm F}$ and consider a nonnormal $A$
together with an orthogonal projection $F$ of rank $1\le s<n$
whose range contains the range of $|A|$. Since $A$ vanishes on
$\ker F$, the block representation used in
Proposition~\ref{prop:fixed-matrix-endpoint} applies to this larger
space as well. In the decomposition $\operatorname{Ran}F\oplus\ker F$
we have
\[
 A=\begin{pmatrix}B&0\\ C&0\end{pmatrix},
 \qquad FA=B\oplus0,\qquad H=[B^*,B],\quad T=C^*C .
\]
The proof of that proposition bounds $d(A)^2$ from below by
$\|H\|_{\mathrm F}^2-\tfrac12\|H_-\|_{\mathrm F}^2$, where $H_-$ is
the negative part of $H$. Its trace estimate depends only on the size
$s$ of the traceless matrix $H$, so the same argument gives
\begin{equation}\label{eq:end-compress}
 \frac{d(FA)^2}{d(A)^2}\le\frac{2s}{s+1}.
\end{equation}
For $s=1$ the numerator vanishes.

Suppose $n\ge3$ and $d(FA)^2/d(A)^2=L_n^2$. Since $2s/(s+1)$
increases with $s$, we must have $s=n-1$, and the nonzero numerator
gives $H\ne0$. Equality in the
trace estimate forces $H_-$ to have rank one and the other $s-1$
eigenvalues of $H$ to have a common positive value $c$. The
completed square and the off-diagonal term in the block formula
for $d(A)^2$ must also vanish, giving
\[
 H=cI-sc\,ee^*,\qquad T=\tfrac12(s-1)c\,ee^*,\qquad BC^*=0
\]
for a unit vector $e$. In particular $Be=0$. Starting with $e_1=e$,
we have $BB^*e_1=(s-1)c e_1$, and hence
$e_2=B^*e_1/\sqrt{(s-1)c}$ is a unit eigenvector of $B^*B$
with eigenvalue $(s-1)c$. On $e_1^\perp$ the relation
$BB^*=B^*B-cI$ now gives, inductively,
\[
 B^*e_j=\sqrt{(s-j)c}\,e_{j+1}\quad(1\le j<s),
 \qquad B^*e_s=0.
\]
Indeed, at each step $B^*$ takes an eigenvector of $BB^*$ for a
positive eigenvalue to an eigenvector of $B^*B$ for that same
eigenvalue. The resulting eigenvalues of $B^*B$ are
$0,(s-1)c,(s-2)c,\ldots,c$, so these $s$ vectors are orthonormal.
Since $C$ kills $e_2,\ldots,e_s$, choosing the unit vector in
$\ker F$ along $Ce_1$ identifies $A$ with a shift. In the order
$e_s,\ldots,e_1,Ce_1/\|Ce_1\|$, its successive nonzero squared
weights are $jc$ for $1\le j\le n-2$, followed by $(n-2)c/2$.
Thus $A$ is a positive multiple of a unitary conjugate of $S_n$,
and $F$ projects onto the polar support of $A$.
Conversely, \eqref{eq:ramp-ratio} gives equality for this shift and
its support projection.

\subsection*{Proof of Theorem~\ref{thm:fixed-size-limit}}

By homogeneity we may normalise $\|A_j\|_{\rm op}=1$.
It suffices to bound the quotient along every sequence
$\lambda_j\to0$. Passing to a subsequence and making a unitary change
of basis for each $j$, write $A_j=U_jP_j$ with $P_j$ diagonal in
decreasing order, $P_j\to P$ and $U_j\to U$. Put $A=UP$.

\emph{When $A$ is nonnormal}, $d(A)>0$ allows us to take a limit before
dividing. The powers $P_j^{1-\lambda_j}$ converge to $P$. On the
support of $P$, the diagonal entries of $P_j$ stay bounded away from
zero, so their $\lambda_j$th powers converge to one. On $\ker P$ the
same powers stay in $[0,1]$ and, after extraction, converge to a
positive contraction $Z$. Thus $\Delta_{\lambda_j}(A_j)\to(I\oplus Z)A$
relative to $\operatorname{Ran}P\oplus\ker P$.

To see why intermediate eigenvalues of $Z$ cannot raise the maximum,
use this decomposition to write $A=\left(\begin{smallmatrix}B&0\\C&0\end{smallmatrix}\right)$.
With $E=Z^2$ one obtains
\[
 d\bigl((I\oplus Z)A\bigr)^2
 =\|[B^*,B]+C^*EC\|_{\mathrm F}^2
  +2\operatorname{tr}(BC^*ECB^*)+\|C^*EC\|_{\mathrm F}^2 .
\]
The right-hand side is convex in $E$. By the spectral theorem, every
positive contraction is a convex combination of projections, so it
suffices to bound the expression for each projection in such a
decomposition. If $E$ is a projection, its positive square root is
$E$ itself and the matrix on the left is $FA$ with $F=I\oplus E$.
For a proper $F$, inequality \eqref{eq:end-compress} gives
$d(FA)\le L_n d(A)$, while $F=I$ gives quotient one. If $n\ge3$ and the limiting quotient equals $L_n$, at least
one proper projection in the combination must attain $L_n$. The
equality analysis above then puts $A$ in $\mathcal O(S_n)$, so that
$\ker P$ is a line. On this line $E$ is a scalar, and convexity
between $0$ and $1$ forces $E=0$, since the endpoint $1$ gives the
strictly smaller quotient one.

\emph{When $A$ is normal}, we prove the bound by induction on $n$.
The case $n=2$ follows from Theorem~\ref{thm:dimension-two}. For
$n\ge3$ set $X_j=P_j^2$ and $D_j=\|[X_j,U_j]\|_{\mathrm F}=d(A_j)$.
Now $D_j\to0$, so errors must be estimated relative to $D_j$. Partition
the indices into $I_+$ and $I_0$ according as their limiting squared
singular value is positive or zero. The normalisation ensures that
$I_+$ is nonempty. Only the block indexed by $I_0\times I_0$ will
require the induction hypothesis.

For the block estimates, temporarily omit the index $j$ from
$P_j,U_j,X_j$ and $\lambda_j$. Thus $X=P^2=\diag(x_1,\ldots,x_n)$
and $W=\Delta_\lambda(UP)$. Decompose the commutator as
\[
 Y=[X,U]=Y_1+Y_2,\qquad
 Y_1=[X^\lambda,U]X^{1-\lambda},\qquad
 Y_2=X^\lambda[X^{1-\lambda},U].
\]
In this basis $(Y_1)_{ik}=\theta_{ik}Y_{ik}$ and
$(Y_2)_{ik}=(1-\theta_{ik})Y_{ik}$, where, for $x_i\ne x_k$,
\[
 \theta_{ik}=\frac{x_i^\lambda x_k^{1-\lambda}-x_k}{x_i-x_k}.
\]
Since $x_i^\lambda x_k^{1-\lambda}$ lies between $x_i$ and $x_k$,
we have $0\le\theta_{ik}\le1$. When $x_i=x_k$, all three entries
vanish and we set $\theta_{ik}=0$. It follows that
$\|Y_1\|_{\mathrm F},\|Y_2\|_{\mathrm F}\le \|Y\|_{\mathrm F}=D_j$.
To recover the two differences in the transformed self-commutator,
define
\[
 (G_t)_{ik}=\frac{2(x_ix_k)^{t/2}}{x_i^t+x_k^t},\qquad
 \operatorname{Her}(M)=\frac{M+M^*}{2},
\]
where $0<t<1$ and a zero denominator gives a zero entry.
Entrywise multiplication by $G_t$, denoted by $\circ$, is contractive
in Frobenius norm since $0\le(G_t)_{ik}\le1$. For any Hermitian $H$
it takes $\operatorname{Her}(HX^t)=\operatorname{Her}(X^tH)$ to
$X^{t/2}HX^{t/2}$. Applying this identity to
$U^*Y_1=(U^*X^\lambda U-X^\lambda)X^{1-\lambda}$ and
$Y_2U^*=X^\lambda(X^{1-\lambda}-UX^{1-\lambda}U^*)$ gives
\begin{equation}\label{eq:end-schur}
 \begin{aligned}
 W^*W-X&=G_{1-\lambda}\circ\operatorname{Her}(U^*Y_1),\\
 X-WW^*&=G_\lambda\circ\operatorname{Her}(Y_2U^*).
 \end{aligned}
\end{equation}

The spectral gap between $I_+$ and $I_0$ bounds both off-diagonal
blocks of $U$ by $O(D_j)$, since $Y_{ik}=(x_i-x_k)U_{ik}$.
Unitarity then implies that the squared singular values of each
diagonal block of $U$ are $1+O(D_j^2)$. Taking their unitary polar
factors gives $V=V_+\oplus V_0$, where
$\|U_{++}-V_+\|_{\mathrm F}$ and $\|U_{00}-V_0\|_{\mathrm F}$
are $O(D_j^2)$ and $\|U-V\|_{\mathrm F}=O(D_j)$.
In \eqref{eq:end-schur} we may therefore replace $U^*Y_1$ and
$Y_2U^*$ by $V^*Y_1$ and $Y_2V^*$ with errors of order $D_j^2$.
Left multiplication by $V^*$, right multiplication by $V$, taking
the Hermitian part and entrywise multiplication by $G_t$ all preserve
the subspace supported on either diagonal block. They also preserve
the subspace formed by the two off-diagonal blocks taken together.
This allows us to estimate the two expressions on these three
orthogonal subspaces separately.

On $I_+\times I_+$ the coefficients $\theta_{ik}$ tend uniformly to
zero. Indeed, the $x_i$ there belong to $[\delta,1]$ for a fixed
$\delta>0$, and the derivative of $x^\lambda$ on that interval is
at most $\lambda/\delta$. Thus the first expression in
\eqref{eq:end-schur} is $o(D_j)$ on this block, while the second is
bounded by $\|Y_{++}\|_{\mathrm F}+o(D_j)$. On the two off-diagonal
blocks together, the entries of $G_{1-\lambda}$ tend uniformly to zero
by the same spectral gap and $1-\lambda\to1$. The first expression
again contributes $o(D_j)$ there, while the second is bounded by the
Frobenius norm of the off-diagonal part of $Y$, up to $o(D_j)$.

On $I_0\times I_0$, replacing $U_{00}$ by $V_0$ in
$Y_{00}=[X_{00},U_{00}]$ changes $Y_{00}$ by $O(D_j^2)$, because
$\|X_{00}\|_{\rm op}\le1$. Each entry of $(Y_1)_{00}$ or $(Y_2)_{00}$
is the corresponding entry of $Y_{00}$ multiplied by $\theta_{ik}$ or
$1-\theta_{ik}$. Both blocks therefore change by $O(D_j^2)$ as well.
After these replacements \eqref{eq:end-schur} applies to the smaller
matrix $V_0X_{00}^{1/2}$. In particular, if
$W_0=\Delta_\lambda(V_0X_{00}^{1/2})$, the sum of the two original
expressions on this block is $[W_0^*,W_0]+O(D_j^2)$.
Writing $m=|I_0|$, the induction hypothesis bounds $\|[W_0^*,W_0]\|_{\mathrm F}$
by $(L_m+o(1))\|[X_{00},V_0]\|_{\mathrm F}$ for $m\ge2$. As the
last norm is $\|Y_{00}\|_{\mathrm F}+O(D_j^2)$, the bound for this
block is $(L_m+o(1))\|Y_{00}\|_{\mathrm F}+o(D_j)$. A
one-dimensional block has zero self-commutator, and an empty block
can be omitted. Adding the squared estimates on the three orthogonal
parts and using $\|Y\|_{\mathrm F}=D_j$ yields
$\limsup_j Q_{\lambda_j}(A_j)\le L_{n-1}$, since $m<n$.

We have thus bounded every subsequential upper limit by $L_n$, with a
strict gap $L_{n-1}<L_n$ at normal limit matrices when $n\ge3$. In these
sizes the shift in \eqref{eq:ramp-ratio} gives the matching lower limit
at zero. For $n=2$ this follows from Theorem~\ref{thm:dimension-two}.
Proposition~\ref{prop:lambda-symmetry} transfers the limit to one.
For $n\ge3$ and any normalised sequence whose quotient tends to $L_n$,
compactness
and the equality analysis in the nonnormal case now force convergence
to the orbit of $S_n$ and $s_{\min}(A_j)^{\lambda_j}\to0$.
Conversely, these two conditions ensure that every convergent
subsequence, in the coordinates chosen above, has limit
$A\in\mathcal O(S_n)$ and $Z=0$ on its one-dimensional kernel.
The limiting quotient is then that of the support compression, which
equals $L_n$ by \eqref{eq:ramp-ratio}. At the right endpoint the same
characterisation follows by taking adjoints, as in the proof of
Proposition~\ref{prop:lambda-symmetry}. \qed

\section*{Provenance}
\phantomsection\addcontentsline{toc}{section}{Provenance}

In July 2026 the author submitted \emph{Low-dimensional thresholds and
optimal weighted-shift bounds for the Aluthge transform} to \emph{Linear
and Multilinear Algebra}. The manuscript proved contraction in size two
for every $\lambda$ and gave counterexamples in size three for every
$\lambda\ne1/2$. For the usual transform it determined the optima for
three- and four-cycles, showed how a zero weight splits a cycle into
paths, and proved $B_\infty=\sup_{n\ge2}\Gamma_n$. It computed the
path constants through $B_5$ and identified the maximisers. The
five-weight path gave $C_{1/2}\ge B_5=1.1306203792\ldots$.

The journal declined the manuscript on 1 December 2026. The author then
gave the submitted manuscript to an AI assistant and asked it to prepare
a version for deposit on Hexagon.

The revised manuscript determines the sharp uniform factor $\sqrt2$ and
the endpoint limits in each fixed size. At $\lambda=1/2$, a reduction to singular matrices gives
contraction for every $3\times3$ matrix, answering the question left
open in July. It also determines the smallest rank of a counterexample
and the optimal factor for matrices with two distinct singular values.

For weighted shifts, the revision proves $\Gamma_n=B_{n-1}$ in every size
and shows that the path constants increase strictly to a supremum over
nondecreasing profiles on the half-line. A twelve-weight path raises the
July lower bound for $C_{1/2}$ to $1.134400\ldots$.
The author's original proofs for the four- and five-weight paths are
shortened by a common curvature estimate and by applying the block
decomposition when an end weight vanishes.

\end{document}